\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\prf}[1]{\hyperref[#1]{\textnormal{Proof}}}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\newcommand{\Leg}[2]{\left(\frac{#1}{#2}\right)}

\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\newcommand{\PhiN}{\Phi_{N,t}}
\newcommand{\J}{\mathcal J}
\newcommand{\qs}{\mathfrak q}
\newcommand{\Th}{\mathcal T}
\newcommand{\RR}{\mathcal R}

\title[Normalized dilations of fourth Franel sums]{Normalized dilations of fourth Franel sums at all prime-power depths}
\hypersetup{pdftitle={Normalized dilations of fourth Franel sums at all prime-power depths},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove two normalized dilation congruences of Sun for fourth Franel polynomials, including arbitrary powers of the prime in the index factors. We also evaluate the sum at minus two modulo the square of every odd prime. For primes greater than three and congruent to three modulo four, a second linear weight gives the correction to the dilation for every positive multiplier. This implies the prime congruence in Sun's Remark 49. We prove the associated integer divisibility at all lengths. Reflection of the summation triangle produces a negative upper binomial index. Two difference operators then leave a four-dimensional space of remainders. Three shifted periods and an antisymmetric moment detect these remainders. At the ordinary complex multiplication point we construct the required Frobenius lift at level two, which also handles the prime five. At the inert primes we use the ramification of the level-one coordinate to isolate an odd row of the transfer. A quadratic pairing determines its eigenvalue up to sign.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
For nonnegative integers $m,N$ and an indeterminate $z$ let
\[
 S_m(z)=\sum_{j=0}^m\binom mj^4 z^j,\qquad
 W_z(N)=\sum_{m=0}^{N-1}(3m+2)S_m(z).
\]
Sun \cite[Conjecture 49]{sun} asked for prime-length evaluations and for two dilation laws whose denominators depend on the multiplier. The evaluation at $z=1$ was treated in \cite[\S6]{pm}. We use the level-ten parametrization from that work. For the other evaluation, at $z=-2$, the relevant point of the level-ten curve lies over an elliptic curve with invariant $1728$. Here we also need to control truncations of arbitrary length, even when a power of the prime divides the index or its successor.

\subsection{Main results}
Throughout, $p$ is a prime, $v_p$ denotes the $p$-adic valuation with $v_p(p)=1$ and $v_p(0)=+\infty$, and $\Zp$ is the valuation ring of $\mathbb Q_p$. Write $(d/p)$ for the Legendre symbol at an odd prime, allowing zero. In particular $(p/5)$ vanishes at $p=5$. Congruences involving divisibility by an integer $M$ at $p$ mean membership of the difference in $M\Zp$. A sum indexed by $m<N$ starts at $m=0$.

\begin{introtheorem}[Normalized dilation]\label{main}
For every positive integer $n$ one has
\begin{align}
 W_1(pn)-p\Leg p5 W_1(n)&\in p^2n^2(n+1)\Zp
                            &&(p\ge5\text{ prime}),\label{one}\\
 W_{-2}(pn)-p W_{-2}(n)&\in p^2n^2\Zp
                       &&(p\text{ prime},\ p\equiv1\bmod4).\label{minus}
\end{align}
\end{introtheorem}
\prf{end}. These are the two statements in \cite[Conjecture 49(ii)]{sun}.
In particular, division by $n^2(n+1)$ in \eqref{one} takes place after proving a bound on the numerator. The target valuation there is
\[
                 2+2v_p(n)+v_p(n+1).
\]
Since consecutive integers are coprime, only one of the last two valuations can be positive. This is why the square in the boundary estimate and the terminal digit argument can be treated separately.

\begin{introtheorem}[Prime sums]\label{second}
For each odd prime $p$ one has
\begin{equation}\label{unw}
 \sum_{m<p} S_m(-2)\equiv
 \begin{cases}
 4a^2-2p& p\equiv1\bmod4,\quad p=a^2+4b^2,\\
 0& p\equiv3\bmod4
 \end{cases}\pmod {p^2}.
\end{equation}
For $p>5$, the earlier evaluation at one gives
\begin{equation}\label{old}
 \sum_{m<p} S_m(1)\equiv
 \begin{cases}
 4a^2-2p& p\equiv 1,4\bmod15,\quad p=a^2+15b^2,\\
 12a^2-2p& p\equiv 2,8\bmod15,\quad p=3a^2+5b^2,\\
 0& p\equiv7,11,13,14\bmod15
 \end{cases}\pmod {p^2}.
\end{equation}
In these formulas $a,b$ are integers.
\end{introtheorem}
\prf{pB}. We include \eqref{old} with credit to \cite[\S\S6.3--6.5]{pm} to specify exactly which part of \cite[Conjecture 49(i)]{sun} is being used. In \eqref{minus} the split case of \eqref{unw} and the dilation come from the same operator on the reflected triangle.

Here is a further consequence of the argument that needs no complex multiplication. For a $p$-adic unit $t$ define
\[
 L_t(N)=\sum_{x+y<N}\binom{x+y}x^4 t^{-1-y}(2x+y+1)
\]
with nonnegative integral indices. Thus $W_1(N)=2L_1(N)$ by symmetry.

\begin{introtheorem}[First moment at a variable argument]\label{moment}
For $p\ge5$, $t\in\Zp^\times$ and $N\ge1$, assume
\[
              (1+4t)(1-16t)\in\Zp^\times .
\]
Let $b_p(t)$ be the unique square root of $(1+4t^p)/(1+4t)$ congruent to $(1+4t)^{(p-1)/2}$ modulo $p$. Then
\[
                   L_t(pN)-p b_p(t)L_{t^p}(N)\in p^2N^2\Zp .
\]
At the excluded point $t=1$, $p=5$, one has instead
\[
                        L_1(N)\in N^2\mathbb Z_5 .
\]
\end{introtheorem}
\prf{pC}. In particular at $t=1$ and $p>5$, $b_p(1)=(5/p)=(p/5)$. The last assertion for five allows the zero factor in \eqref{one}.

In the notation of \cite{sun}, equations \eqref{one} and \eqref{minus} are (3.3) and (3.4), respectively. We also address the formula cited separately in Remark~49. It is useful to distinguish the original weight from a second linear moment
\[
 M(n)=\sum_{k<n}\sum_{j=0}^k(2k-j+1)\binom kj^4(-2)^j
             =-\tfrac12 L_{-1/2}(n).
\]
\begin{introtheorem}[The inert correction and Sun's earlier Conjecture 3.1]\label{extra}
For primes $p\ge5$, put $\chi=\Leg{-1}p$. For every $n\ge1$ one has
\begin{align}
 M(pn)&\equiv p\chi M(n)\pmod{p^2n^2},\nonumber\\
 W_{-2}(pn)&\equiv p W_{-2}(n)+\tfrac{3p}2(\chi-1)M(n)\pmod{p^2n^2}.\label{correct}
\end{align}
Moreover for every odd prime $p$ and every positive integer $n$,
\[
 W_{-2}(p)\equiv\frac p2\left(1+3\Leg{-1}p\right)\pmod{p^2},
 \qquad \frac{2 W_{-2}(n)}{n}\in\mathbb Z .
\]
\end{introtheorem}
\prf{pD}. The last two assertions together with \eqref{unw} are the three statements of \cite[Conjecture~3.1]{early}. In particular the prime formula is precisely \cite[Remark~49]{sun}. The second term in \eqref{correct} is essential at the inert primes. The specialization to $\chi=1$ agrees with \eqref{minus}.

The method uses explicit difference operators whose boundary terms carry two powers of the multiplier. The resulting quotient has four residual coordinates, and shifted identities determine all four. The construction uses the modular method of Beukers \cite[\S5]{beukers} for the lift, but does not apply a general truncation theorem to the fourth Franel series. Beukers lists the differential equation and coefficients under Cooper's $s_{10}$ in \cite[\S9.12]{beukers} and singles out this exceptional case in \cite[Remark 1.14]{beukers}. The main work is to transfer a weighted period as an exact identity in a small quotient and to control the denominators incurred in reducing to that quotient.

\section{Proof strategy and dependencies}
Use $u=-1-y$, $v=x$, $X=2v-u$. The two independent linear weights are $X$ and $3u+2$. Three shifted solutions of the Franel equation detect the symmetric part of a remainder. A derivative in the second shift detects the coefficient of $X$. This separates the elementary first moment from the modular contribution.
\tikzset{box/.style={draw,thin,rounded corners=2pt,align=center,font=\small,text width=40mm,minimum height=11mm},main/.style={box,thick,fill=black!6},ext/.style={box,dashed,draw=citeblue},arr/.style={-{Stealth[length=2mm]}}}
\begin{center}
\begin{tikzpicture}
\node[box] (b) at (-5,0) {Boundary\\Lemma~\ref{bd}};
\node[box] (d) at (0,0) {Division\\Lemma~\ref{division}};
\node[box] (s) at (5,0) {Shifted moments\\Lemma~\ref{jets}};
\node[box] (g) at (-5,-1.8) {Digit blocks\\Lemma~\ref{blocks}};
\node[box] (n) at (0,-1.8) {Normal forms\\Proposition~\ref{forms}};
\node[ext] (pm) at (5,-1.8) {Level ten\\\cite[\S6]{pm}};
\node[main] (c) at (-5,-3.6) {Theorem~\ref{moment}\\First moment};
\node[box] (r) at (0,-3.6) {Split lift\\Lemma~\ref{lift}};
\node[box] (cm) at (5,-3.6) {CM point\\Lemma~\ref{cm}};
\node[box] (te) at (-5,-5.4) {Terminal factor\\Section~\ref{terminal}};
\node[main] (a) at (0,-5.4) {Theorem~\ref{main}\\Dilations};
\node[main] (p) at (5,-5.4) {Theorem~\ref{second}\\Prime sums};
\node[box] (h) at (-5,-7.2) {Level-one period\\Lemma~\ref{levelone}};
\node[box] (l) at (0,-7.2) {Pairing and odd row\\Lemmas~\ref{isometry}, \ref{oddrow}};
\node[main] (e) at (5,-7.2) {Theorem~\ref{extra}\\Inert correction};
\draw[arr] (h)--(l);
\draw[arr] (l)--(e);
\draw[arr] (p)--(e);
\draw[arr] (a.south east)--(e.north west);
\foreach \x/\y in {b/g,d/n,s/n,g/n,pm/s,pm/cm,n/c,cm/r,c/te,te/a,r/a,n/r,r/p,cm/p}
 \draw[arr] (\x)--(\y);
\end{tikzpicture}
\end{center}
Each arrow runs from an input to a use. Thin borders mark intermediate arguments, shaded boxes main statements and dashes external inputs. The boundary calculation is also used directly for Theorems~\ref{main}--\ref{moment}. The level-ten input is verified in Section~\ref{ordinary} before being specialized. The lifting method in Lemma~\ref{lift} uses \cite[\S5]{beukers}. The earlier evaluation in Theorem~\ref{second} uses \cite[\S6]{pm}. The inert case at minus two uses the classical Eisenstein congruence. For Theorem~\ref{extra} the shifted tests and the fibre coordinates also enter the pairing argument. We use the prime-sum calculation to determine the sign of the odd eigenvalue. The point of the terminal step is to gain $n+1$ after attaining the full square of $n$.

\section{Reflection and a boundary divisible by a square}
We work at primes $p\ge5$ through Section~\ref{terminal}. For a unit $t$ and positive integer $N$ let
\[
 \PhiN(G)=\sum_{m=0}^{N-1}t^{m-N}
       \sum_{v=0}^m\binom{m-N}{v}^{\!4}G(m-N,2v-m+N).
\]
Here $G$ is a function of $u,X$. The binomial coefficient at a negative integer is defined by its falling product. Since $\binom{-1-y}v=(-1)^v\binom{y+v}v$, the substitution $u=m-N=-1-y$, $v=x$ gives
\begin{align}
 L_t(N)&=\PhiN(X),\nonumber\\
 \sum_{k<N} S_k(t^{-1})&=t\PhiN(1),&
 W_{t^{-1}}(N)&=\frac{t}{2}\PhiN\big(3X-(3u+2)\big).\label{reflection}
\end{align}
Indeed $m=N-1-y$ allows $0\le x\le N-1-y$. Setting $k=x+y$ and $j=y$ therefore gives each pair $0\le j\le k<N$ once. The fourth power removes the sign and $t\cdot t^{m-N}=t^{-j}$. Finally
\[
 X=2x+y+1,\quad 3u+2=-1-3y,\quad
 \frac{3X-(3u+2)}{2}=3(x+y)+2,
\]
which accounts for both linear weights.

The ring $\RR=\Zp\langle u,X\rangle$ consists of the power series with coefficients tending to zero in increasing total degree. They converge at all integral arguments and can be translated by integral constants. We use two pairs of quadratic polynomials,
\[
\begin{array}{lll}
 A_+=u(4u+X),& B_+=u(4u-X),&
 P_+=(5X^2+u^2)/2,\\
 A_-=X^2+4Xu+5u^2,& B_-=-X^2+4Xu-5u^2,& P_-=-2Xu .
\end{array}
\]
Direct multiplication gives
\begin{equation}\label{cancel}
         (u-v)^4 A_\pm+v^4 B_\pm=u^4 P_\pm,\qquad v=(u+X)/2 .
\end{equation}
Define the difference operators
\begin{equation}\label{op}
 \J_{\pm,t}Q=P_\pm Q
        -t(A_\pm Q)(u+1,X-1)-t(B_\pm Q)(u+1,X+1).
\end{equation}

\begin{lemma}[Boundary]\label{bd}
For $Q\in\RR$ and either choice of sign,
\[
                   \PhiN(\J_{\pm,t}Q)\in N^2\Zp .
\]
\end{lemma}
\begin{proof}
Write $C=A_\pm Q$, $E=B_\pm Q$. By \eqref{cancel}, at a given $u=m-N<0$ the first term multiplied by $\binom uv^4$ is
\[
          \binom{u-1}{v}^{\!4} C(u,X)
          +\binom{u-1}{v-1}^{\!4} E(u,X)
\]
where the second summand is zero at $v=0$. This uses the exact identities for the ratios $(u-v)/u$ and $v/u$. Cancel against the two shifts in the preceding row. There is no predecessor for the first summand at $v=m$, including $m=0$. Its contribution is
\[
 \sum_{m=0}^{N-1} t^{m-N}\binom Nm^4 C(m-N,m+N),
\]
since $\binom{m-N-1}m=(-1)^m\binom Nm$. For $g=\gcd(N,m)$ both arguments of $C$ are divisible by $g$, hence its value by $g^2$. Also $N/g$ divides $\binom Nm$ by $m\binom Nm=N\binom{N-1}{m-1}$ when $m>0$, and $g=N$ when $m=0$. Each term is therefore divisible by $N^2$.

The unused outgoing shifts in the last row give
\[
 -\sum_{v=0}^{N-1}(C(0,2v)+E(0,2v+2))
           =E(0,0)-E(0,2N)
\]
because $\binom{-1}v^4=1$ and $C(0,X)+E(0,X)=0$. The two values on the right are divisible by $N^2$ by homogeneity of $B_\pm$. This treats every edge and corner.
\end{proof}

\section{Reduction of analytic functions}
In the following reductions coefficients may also lie in a $p$-adically complete, separated, $p$-torsion-free $\Zp$-algebra $\mathcal O$. Divisibility will mean coefficientwise divisibility. For $a\in\mathcal O$ the order used in coefficient estimates is $\nu(a)=\sup\{r\ge0:a\in p^r\mathcal O\}$, with $r$ integral. In particular $\nu(ab)\ge\nu(a)+\nu(b)$, and separation makes $\nu(a)$ finite for $a\ne0$. Write $\RR_{\mathcal O}=\mathcal O\langle u,X\rangle$. A series in this ring is called restricted. For an element $s$ assume that $1+4s$ and $1-16s$ are units of $\mathcal O$.

\begin{lemma}[Division with loss only in the transverse degree]\label{division}
Let $p\ge5$. Suppose the coefficients of total degree $d\ge2$ in $G$ have valuations at least $1+d/2$, with their valuations minus $d/2$ tending uniformly to infinity. Then
\begin{equation}\label{reduce}
 G=\J_{+,s}Q_++\J_{-,s}Q_-+a+b u+cX^2+d_1 X,
 \qquad Q_\pm\in p^2\RR_{\mathcal O},
\end{equation}
with $a,b,c,d_1\in\mathcal O$. The constant and linear coefficients of $G$ need only be integral.
\end{lemma}
\begin{proof}
First treat polynomials. For $U=u^i X^j$ the top homogeneous terms of the two images are
\[
 \frac12\big((1-16s)u^2+5X^2\big)U,\qquad
 -2(1+4s)uXU .
\]
The minus image has $X$-degree at most $j+1$. Indeed the $X^2$ parts of $A_-,B_-$ multiply the difference of $(X-1)^j$ and $(X+1)^j$. The plus image contains $5u^iX^{j+2}/2$, and every other term has $X$-degree at most $j$, since the coefficients of $uX$ in $A_+,B_+$ are opposite.

Reduce $u^a X^b$ as follows.
\begin{enumerate}
\item If $a,b\ge1$, subtract the suitable multiple of $\J_{-,s}(u^{a-1}X^{b-1})$. Every new term has lower total degree and $X$-degree at most $b$.
\item If $b=0$ and $a\ge2$, use $\J_{+,s}(u^{a-2})$ with the unit coefficient $(1-16s)/2$. The other term of the same degree is a multiple of $u^{a-2}X^2$. Retain $X^2$ if $a=2$, and otherwise use the preceding rule. No power of $X$ above two is introduced.
\item If $a=0$ and $b\ge3$, use $\J_{+,s}(X^{b-2})$ with coefficient $5/2$. Every new term has $X$-degree at most $b-2$. The only other top-degree term is mixed, so the first rule lowers its degree.
\end{enumerate}
All paths terminate with the indicated four monomials. The sole possible loss is at five, at most one digit per use of the third rule. Starting at $X$-degree $b$, at most $\max(0,\lfloor(b-1)/2\rfloor)$ such steps occur on any path. This estimate applies to the coefficients of the two quotients as well as the remainder. In particular an input of total degree $d\ge2$ and valuation at least $1+d/2$ gives coefficients of valuation at least two, by integrality of the valuation. Summing the reductions converges in coefficient norm by the second hypothesis. Translation is continuous for this norm, giving \eqref{reduce}.
\end{proof}

\section{One digit on the reflected triangle}
For a unit $t$ let $s$ be a unit with $t^p/s\in1+p\mathcal O$. In formal applications $t$ and $s$ can vanish at the cusp, provided the quotient $t^p/s$ belongs to $1+p\mathcal O$. For $a\in1+p\mathcal O$ set $a^u=\exp(u\log a)$. The logarithm and exponential are the series at one and zero respectively. They converge here since $k-v_p(k)$ and $k-v_p(k!)$ tend to infinity for $p>2$. Write $(b)_i=\prod_{j=0}^{i-1}(b+j)$, with the empty product equal to one. Define
\[
 g(b)=\prod_{\ell=1}^{p-1}(1+pb/\ell),\qquad
 F_0(b)=\sum_{j=0}^{b-1}\log g(j)\quad(b\in\mathbb Z_{\ge0}),
\]
\[
 C(u,v)=\exp(F_0(u)-F_0(v)-F_0(u-v)).
\]
We justify their restricted continuations below. For $0\le i,j<p$ put
\begin{equation}\label{digit}
 \kappa_{ij}(u,v)=C(u,v)
 \frac{(1+pu)_i}{(1+pv)_j}
 \begin{cases}
  1/(1+p(u-v))_{i-j}&i\ge j,\\
  \prod_{h=0}^{j-i-1}(p(u-v)-h)&i<j.
 \end{cases}
\end{equation}
Our digit operator is
\begin{equation}\label{T}
 \Th_{t,s}G=(t^p/s)^u\sum_{0\le i,j<p}t^i \kappa_{ij}(u,v)^4
                           G(pu+i,pX+2j-i),
 \qquad v=(u+X)/2.
\end{equation}

\begin{lemma}[Digit blocks]\label{blocks}
For an integral affine polynomial $G$, the series $\Th_{t,s}G$ satisfies the bounds in Lemma~\ref{division}. At numerical unit arguments $s,t\in\Zp^\times$,
\begin{equation}\label{connect}
          \Phi_{pN,t}(G)-\Phi_{N,s}(\Th_{t,s}G)\in p^4 N^4\Zp.
\end{equation}
\end{lemma}
\begin{proof}
Let $s_k(b)$ be the polynomial $\sum_{j=0}^{b-1}j^k$. In the basis of falling factorials, summation raises degree by one and divides the term of degree $h$ by $h+1$. Thus $s_k$ has degree $k+1$ and coefficients of valuation at least $-\lfloor\log_p(k+1)\rfloor$. With $H^{(k)}=\sum_{\ell=1}^{p-1}\ell^{-k}$ we have
\[
 F_0(b)=\sum_{k\ge1}\frac{(-1)^{k-1}p^k}{k}H^{(k)}s_k(b).
\]
The $k$th term has valuation at least $k-v_p(k)-\lfloor\log_p(k+1)\rfloor$. This proves restricted convergence. The first two terms have valuation at least three since $H^{(2)}\equiv0\bmod p$ by power sums and $2H^{(1)}\equiv-pH^{(2)}\bmod p^2$ by pairing. The third term has valuation at least four. At $k=4,p=5$ the expression $s_4(b)=b^5/5-b^4/2+b^3/3-b/30$ shows that the mixed difference in $\log C$ has integral coefficients, giving valuation four there. At $k=5,p=5$ the vanishing of $H^{(5)}$ modulo five gives valuation at least four. For $k\ge6$ the general bound is at least $1+(k+1)/2$. This follows directly for $6\le k\le 8$ and then from $k-2\log_5(k+1)\ge1+(k+1)/2$ for $k\ge9$.

Consequently every coefficient of total degree $d$ in $\log C$ has valuation at least $1+d/2$, with excess tending to infinity. The exponential preserves the bound for positive degrees. Indeed a product of $h$ positive-degree terms divided by $h!$ has valuation at least $d/2+h-h/(p-1)$, and for $h=1$ there is no factorial loss. If $h$ stays bounded as $d$ increases some individual degree grows, while if $h$ grows the excess grows directly. The remaining factors in \eqref{digit} have degree-$d$ coefficients divisible by $p^d$. The factor $(t^p/s)^u$ has bound $d-v_p(d!)$, at least $1+d/2$ for $d\ge2$ by checking $2,3$ directly and then using $v_p(d!)\le d/4$. An affine $G$ after substitution has linear coefficients divisible by $p$. Products preserve all these bounds, including the case of two linear terms. This proves the analytic estimate. Also $g(-1-b)=g(b)$ implies $F_0(-b)=-F_0(b)$ by the difference equation, first on integers and then identically by restricted continuation. In particular $\log C$ has neither linear nor quadratic terms.

For nonnegative $v$ and integers $u\ge v$, splitting factorials at multiples of $p$ proves
\[
       \binom{pu+i}{pv+j}=\binom uv \kappa_{ij}(u,v).
\]
For fixed $v$ both sides are restricted analytic functions of $u$ over $\mathbb Q_p$, so the identity persists at negative integers. Here vanishing on a sequence tending to zero forces a restricted function to be identically zero, by its lowest nonzero term. To obtain \eqref{connect}, write the outer index in $\Phi_{pN,t}$ as $pm+i$ and the lower one as $pv+j$. The only surplus terms of the digit operator have $v=m$ and $j>i$. In these terms the numerator contains $p(u-v)=-pN$ and the denominator is a unit. The fourth power proves the claimed bound.
\end{proof}

\section{Detecting the four remainders}
Write $D=t\,d/dt$, $F(t)=\sum_{m\ge0} S_m(1)t^m$, and define $\qs(t)=t+\cdots$ initially as the unique formal solution in $t\mathbb Q[[t]]$ with leading coefficient one of
\[
 D\log\qs=1/(F\sqrt P),\qquad P=1-12t-64t^2=(1+4t)(1-16t),
\]
using the square root with constant term one. Explicitly, integrate the zero-constant series $1/(F\sqrt P)-1$ with respect to $dt/t$, take the exponential and multiply by $t$. Write $t(q)$ for the compositional inverse of $\qs$. Section~\ref{ordinary} identifies $t(q)$ with an integral modular coordinate, giving integrality of both inverse series. All shift computations are in characteristic zero. A polynomial or a restricted function of $u,X$ will be tested on a positive triangle with small formal displacements $\epsilon,\delta$. Define
\begin{align}
 K_{m,v}(\epsilon,\delta)&=
 \left(\frac{(1+\epsilon)_m}
 {(1+\delta)_v(1+\epsilon-\delta)_{m-v}}\right)^4,\nonumber\\
 \mathcal P_{\epsilon,\delta;t}(G)
 &=\sum_{m\ge0}t^m\sum_{v=0}^m K_{m,v}(\epsilon,\delta)
       G(m+\epsilon,2v-m+2\delta-\epsilon).\label{positive}
\end{align}
Only coefficients through degree two in the shifts will be used. For each $m$ these coefficients exist by restricted convergence and finite division in characteristic zero. If $G$ has coefficients that are themselves integral formal power series in $t$, they stay inside the expression. In particular \eqref{positive} commutes with multiplication by such coefficients.

Let $\xi_\pm$ be the two roots of $5(2\xi-1)^2+1=0$. Put
\begin{align*}
 \mathcal S_t(G)&=\tfrac12\sum_{\xi=\xi_\pm}\mathcal P_{\epsilon,\xi\epsilon;t}(G)
                                  \pmod{\epsilon^3},\\
 \mathcal A_t(G)&=\tfrac12[\delta]\mathcal P_{0,\delta;t}(G).
\end{align*}
The first expression is rational over the coefficient field. No integral specialization of $\xi_\pm$ is used, even when $p=5$.

\begin{lemma}[Shifted moments]\label{jets}
Both tests annihilate $\J_{+,t}Q$ and $\J_{-,t}Q$ for every restricted $Q$. They detect the four remainders in \eqref{reduce} uniquely over formal series fields. More precisely,
\begin{align}
 \mathcal S_t(1)&=F(t)\exp\big(\epsilon\log(\qs(t)/t)\big)\pmod{\epsilon^3},
 &\mathcal S_t(X)&=0,\label{S}\\
 \mathcal A_t(X)&=(1+4t)^{-1/2},&
 \mathcal A_t(1)&=\mathcal A_t(u)=\mathcal A_t(X^2)=0.\label{A}
\end{align}
\end{lemma}
\begin{proof}
In each row $m\ge1$ use \eqref{cancel} with $u=m+\epsilon$, and the two predecessor identities obtained from \eqref{positive}. At the left edge the missing predecessor contributes a factor $\delta^4/(m+\epsilon)^4$. At the right edge the corresponding factor is $(\epsilon-\delta)^4/(m+\epsilon)^4$. Neither enters through degree two. Thus the sole surviving expression is the zeroth row
\[
           P_\pm(\epsilon,2\delta-\epsilon) Q(\epsilon,2\delta-\epsilon).
\]
It gives zero for $\mathcal A$ by degree. For $\mathcal S$, the choice of roots kills $P_+$ and averaging kills $P_-$ through degree two. Reflection $v\mapsto m-v$ and $\delta\mapsto\epsilon-\delta$ gives all the parity zeros in \eqref{S}--\eqref{A}. Moreover the matrix of the three coefficients of $\mathcal S_t$ on $1,u,X^2$ at $t=0$ is diagonal with entries $1,1,-1/5$. At zero $\mathcal A_t(X)=1$. Thus the combined matrix is invertible in characteristic zero.

For inputs independent of $t$, multiplying by $u$ acts as $\mathcal D=D+\epsilon$ on $\mathcal S$ and as $D$ on $\mathcal A$. Applying the latter test to
$\J_{-,t}1=-2X((1+4t)u+2t)$ yields the differential equation $((1+4t)D+2t)\mathcal A_t(X)=0$ with initial value one, proving \eqref{A}.

Write $Y=\mathcal S_t(1)$ and $Z=\mathcal S_t(X^2)$. Applying $\mathcal S$ to $\J_{+,t}1$ and $\J_{-,t}X$ gives
\begin{align*}
 5Z&=((16t-1)\mathcal D^2+28t\mathcal D+12t)Y,\\
 (2(1+4t)\mathcal D+2t)Z&=(10t\mathcal D^2+12t\mathcal D+4t)Y.
\end{align*}
Elimination, with $\mathcal D t=t(\mathcal D+1)$, gives $\mathcal L(\mathcal D)Y=0$ with
\[
 \mathcal L(D)=D^3-2t(2D+1)(3D^2+3D+1)
                         -4t^2(D+1)(4D+3)(4D+5).
\]
In particular $\mathcal L(D)F=0$ at $\epsilon=0$. Put
\[
 P=1-12t-64t^2,\qquad A=-4t-60t^2,\qquad
 J(f)=P(2fD^2f-(Df)^2)+(DP)fDf+A f^2.
\]
By expansion $DJ(f)=2f\mathcal L(D)f$, so $J(F)=0$ by the constant term. We recall the product rule of \cite[\S6.4, proof of (F11)]{pm}, including its verification here. We use only $w=D\log\qs=1/(F\sqrt P)$ from the definition above. Then
\[
 \mathcal L(D)(F(t) Z_0(\qs(t)))=
 (1-12t-64t^2)F(t)(D\log\qs(t))^3
                 \left(q\frac{d}{dq}\right)^3 Z_0(q)\bigg|_{q=\qs(t)} .
\]
Indeed, put $h=DF/F$ and $k=DP/(2P)$. Then $Dw/w=-h-k$. The coefficient of the second logarithmic derivative of $Z_0$ on the left is $3PFw^2(h+Dw/w+k)=0$. The coefficient of the first, divided by $Fw$, is
\[
 P(2Dh+h^2+2kh-Dk-2k^2)+A+D^2P/2=J(F)/F^2=0.
\]
Here $Dk+2k^2=D^2P/(2P)$. The zeroth coefficient vanishes by the equation for $F$. This calculation also holds for formal logarithms by the same differentiation rules. Take $Z_0=q^\epsilon$ formally and divide by $t^\epsilon$. The right side vanishes modulo $\epsilon^3$, and the left becomes $\mathcal L(\mathcal D)$ applied to the claimed expression for $Y$. It has constant coefficient one in $t$. The recurrence uniquely determines every positive degree since $(m+\epsilon)^3$ is invertible for $m\ge1$. This proves \eqref{S}.
\end{proof}

We describe explicitly how the tests interact with the digit map. Use the notation $G\sim_s H$ if $G-H$ is a sum $\J_{+,s}Q_++\J_{-,s}Q_-$ with $Q_\pm\in p^2\RR_{\mathcal O}$. Take a coefficient algebra $\mathcal O$ embedded in $\Zp[[t]]$ with injective reduction modulo $p$, containing the coefficients used below. We require the units of Lemma~\ref{division} and $t^p/s\in1+p\mathcal O$. For the formal calculation in \eqref{T} it is this ratio, rather than separate inverses of $t,s$, that is needed. The maps of \eqref{positive} with argument $s(t)$ are well defined since $s$ begins in degree $p$.

\begin{proposition}[Normal forms of one digit]\label{forms}
Let $s=t^p$ or $s=t(\qs(t)^p)$, where $t(q)$ is the formal inverse identified below with the level-ten parameter. With $b=( (1+4s)/(1+4t))^{1/2}$ chosen to have constant coefficient one, we have
\begin{equation}\label{X}
                \Th_{t,s}X\sim_s p b X .
\end{equation}
For the second choice of $s$, put $\Psi=F(t)/F(s)$ and $\rho=D\log s$. Then
\begin{equation}\label{canonical}
 \Th_{t,s}1\sim_s \Psi,\qquad
 \Th_{t,s}u\sim_s D\Psi+\Psi\rho\,u .
\end{equation}
Here the claims use the indicated coefficients in $\mathcal O$. In fact \eqref{X} holds for any $s$ with leading term $t^p$ satisfying the preceding ring hypotheses, provided $1+4t$ is a unit. In that case $b$ exists in $\mathcal O$ by Hensel lifting. Indeed its square reduces to $(1+4t)^{p-1}$, and twice the chosen residue $(1+4t)^{(p-1)/2}$ is a unit. The value at the cusp is one. A ring for the second choice and its specialization are given in Section~\ref{ordinary}.
\end{proposition}
\begin{proof}
Use \eqref{positive} with $s$ in place of $t$. The exact shifted product formula for $M=pm+i$, $V=pv+j$, $0\le i,j<p$, $0\le V\le M$ is
\begin{equation}\label{shift}
 K_{m,v}(\epsilon,\delta)\,
 \kappa_{ij}(m+\epsilon,v+\delta)^4
 =C(\epsilon,\delta)^4 K_{M,V}(p\epsilon,p\delta).
\end{equation}
Indeed the factors divisible by $p$ before shifting reduce the large product to the small one. The complete unit products for the three factorials are
\[
 \prod_{\ell=0}^{m-1}g(\ell+\epsilon),\qquad
 \prod_{\ell=0}^{v-1}g(\ell+\delta),\qquad
 \prod_{\ell=0}^{m-v-1}g(\ell+\epsilon-\delta).
\]
Their ratio is $C(m+\epsilon,v+\delta)/C(\epsilon,\delta)$ by the difference equation for $F_0$. The remaining factors are exactly the partial products in \eqref{digit}. In the borrow case $j>i$, write the last factorial starting from length $p(m-v)$ and remove $j-i$ factors. They give the numerator $\prod_{h=0}^{j-i-1}(p(m-v+\epsilon-\delta)-h)$, which proves the same formula. Surplus terms with $v=m$ and $j>i$ have a fourth power of $\epsilon-\delta$. Also $C(\epsilon,\delta)^4=1$ through degree two by Lemma~\ref{blocks}. Thus
\begin{equation}\label{jetsT}
 \mathcal P_{\epsilon,\delta;s}(\Th_{t,s}G)
  =(t^p/s)^\epsilon\mathcal P_{p\epsilon,p\delta;t}(G)
                      \pmod{(\epsilon,\delta)^3}.
\end{equation}
Here the factor on the right is the truncated exponential in $\epsilon$. The coefficientwise operations are legitimate even at large $m$ since every fixed $t$-degree receives only finitely many rows.

For $G=X$ the symmetric test gives zero, and the second test gives $p(1+4t)^{-1/2}$. For $p b X$ at $s$, the same two tests are zero and $p b(1+4s)^{-1/2}=p(1+4t)^{-1/2}$, respectively. This step uses only the preceding ring hypotheses and imposes no canonical condition on $s$. For $G=1$ and $s=t(\qs(t)^p)$ we use $\qs(s)=\qs(t)^p$. The symmetric test gives
\[
 (t^p/s)^\epsilon F(t)(\qs(t)/t)^{p\epsilon}
            =\Psi F(s)(\qs(s)/s)^\epsilon .
\]
For $G=u$ the same expression before multiplication by $(t^p/s)^\epsilon$ is differentiated by $D+p\epsilon$. Equivalently, differentiate the last display by $D$ and add $\epsilon\rho$ times that display. This yields the symmetric test of $D\Psi+\Psi\rho u$ because differentiation of a function of $s$ uses $\rho s\,d/ds$. Both antisymmetric tests vanish.

Finally apply Lemmas~\ref{division} and \ref{blocks} to the differences in the proposition. Lemma~\ref{jets} kills the two images and identifies the remaining coefficients uniquely, so they are zero by injectivity of the formal expansion. The divisibility $p^2$ of the quotients comes from division before testing. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{moment}]\phantomsection\label{pC}
For $s=t^p$ use the $p$-adic completion of
$\Zp[t,(1-16t)^{-1},(1+4t)^{-1},(1-16t^p)^{-1},(1+4t^p)^{-1}]$.
Expansion at zero is injective modulo $p$ after clearing denominators, hence injective on the completion by successive division. The square root in \eqref{X} is the Hensel lift of $(1+4t)^{(p-1)/2}$, a unit. Evaluation at any unit satisfying the hypotheses is continuous, so \eqref{X} and Lemmas~\ref{blocks}, \ref{bd} prove the first assertion.

For $p=5,t=1$ one has
\[
 \J_{-,1}Q(u)=-2X\big(u Q(u)+(4u+2)Q(u+1)\big).
\]
For $e_j(u)=(u+1/2)_j$ the operator in parentheses gives
$5e_{j+1}-(j+1/2)e_j$. Set
\[
 a_0=-2,\qquad a_j=\frac{5a_{j-1}}{j+1/2}\quad(j\ge1).
\]
These are integral at five and tend to zero. Indeed the number of factors divisible by $5^k$ among $3,5,\ldots,2j+1$ is at most $j/5^k+1$, giving a loss at most $j/4+\lfloor\log_5(2j+1)\rfloor$. This is at most $j$ for $j\ge2$ and $j=1$ is direct. Thus $Q=\sum a_j e_j$ is restricted integral and the operator in parentheses gives exactly one. Lemma~\ref{bd} proves the last assertion of Theorem~\ref{moment}.
\end{proof}

\section{A split lift through level two}\label{ordinary}
The point $t_0=-1/2$ is ordinary for the primes in \eqref{minus}. We construct a specialization of the second lift of Proposition~\ref{forms}, including at the prime five dividing the Franel level.

\subsection{Coordinates and the complex multiplication point}
For $\operatorname{Im}\tau>0$ set $q=e^{2\pi i\tau}$ and $\partial=q\,d/dq$. Write
\[
 \eta_m=q^{m/24}\prod_{n\ge1}(1-q^{mn}),\quad
 \Delta=\eta_1^{24},\quad j=E_4^3/\Delta,\qquad
 E_k=1-\frac{2k}{B_k}\sum_{n\ge1}\left(\sum_{d\mid n}d^{k-1}\right)q^n
\]
for even $k\ge2$, where $\sum_{k\ge0}B_k z^k/k!=z/(e^z-1)$. The level-one Eisenstein series have the normalization $E_k(0)=1$ in the $q$-coordinate. We use $E_2$ as a quasimodular form. Write $X_0(N)$ for the compact modular curve of the subgroup $\Gamma_0(N)$ of $\mathrm{SL}_2(\mathbb Z)$ with lower left entry divisible by $N$. We use the coordinates of \cite[\S6.3, (F8)]{pm}. To avoid assuming an identification of periods, in this subsection and the next we let $t=t(q)$ denote the candidate modular parameter on the right below. We will show that it equals the formal inverse defined in Section~6. Put
\[
 x=\frac{\eta_2\eta_{10}^3}{\eta_1^3\eta_5},\quad
 d=1+8x+20x^2,\quad t=t(q)=\frac{x(1+4x)(1+5x)}{d^2}.
\]
The variable $x$ here is a coordinate on $X_0(10)$, independent of the earlier integer index. For completeness the eta exponents $e_m$ at $m=1,2,5,10$ are $-3,1,-1,3$. In the eta-quotient criterion of Newman and its cusp order formula, in the form recorded in \cite[Theorems 2.4 and 2.5]{ajr}, the weight is zero, the two sums $\sum m e_m,\sum (10/m)e_m$ are $24,-24$, and $\prod m^{e_m}=400$ is a square. Thus $x$ is a modular function with trivial character. For squarefree level ten the order at a cusp of denominator $c\mid10$ is
\[
         \frac{10}{24c}\sum_{m\mid10} e_m\frac{\gcd(c,m)^2}{m}.
\]
These orders are $-1,0,0,1$, respectively, at $c=1,2,5,10$. The eta function has no interior zeros, so $x$ has a single simple pole and gives a coordinate. This candidate has an inverse in $t\mathbb Z[[t]]$ since $t=q+O(q^2)$ has integral coefficients. Denote the candidate inverse temporarily by $q_*(t)$. At level two put
\begin{equation}\label{coord}
\begin{aligned}
 r&=\frac{\eta_2^{24}}{\eta_1^{24}}=\frac{x(1+5x)^5}{1+4x},
 & U&=\partial\log r=2E_2(q^2)-E_2(q),\\
 R&=\frac{d}{1+30x+100x^2}, & T&=UR .
\end{aligned}
\end{equation}
To check the rational formula for $r$, recall that the eta quotient is the ratio $\Delta(2\tau)/\Delta(\tau)$, with one simple zero and one simple pole at the two cusps of $X_0(2)$. It is therefore a coordinate there. Its pullback has degree six by the group indices $18,3$. The claimed rational function of $x$ also has degree six. Comparing the series through $q^{12}$ suffices because a difference has at most twelve poles counted with multiplicity. The certificate in \texttt{fibre.py} uses only products of $1-q^j$. Differentiation gives $U$. Likewise
\[
                 j(\tau)=\frac{(1+256r)^3}{r}
\]
by comparing the two degree-three functions from $q^{-1}$ through $q^6$, using $j=E_4^3/\Delta$. The only interior zero of $U$ occurs at $r=-1/64$. Indeed $r$ is a coordinate so $\partial\log r$ can vanish inside only at a ramification point in the upper half-plane. The group $\Gamma_0(2)$ has no elliptic point of order three (the trace-one characteristic polynomial has no root modulo two) and the order-two point is the simple root of $j-1728$ on the $r$-line, by
\[
             j-1728=(512r-1)^2(64r+1)/r .
\]

\subsection{Verification of the period identities}
We give a direct check of the input from \cite[\S6.3]{pm}. At the cusps $U$ has nonzero constant terms in the respective weight-two coordinates by the orders of $r$. At the elliptic point it has a simple zero in the upper half-plane by local ramification of order two. Consequently the weight-zero quotients $E_4/U^2$ and $E_6/U^3$ on the $r$-line have at most a simple pole at $r=-1/64$ and no others. The Laurent terms of degrees zero and one at the cusp $q=0$ give
\[
 B=\frac{E_4}{T^2}=\frac{1+256r}{(1+64r)R^2},\qquad
 C_6=\frac{E_6}{T^3}=\frac{1-512r}{(1+64r)R^3}.
\]
In fact $U=1+24q+O(q^2)$, while the first coefficients after the constant terms in $E_4,E_6$ are $240,-504$. Differentiate the rational formulas to get
\[
 \partial\log x=T\frac{(1+4x)(1+5x)}{d},\qquad
 W=\frac{\partial\log t}{T}=\frac{(1-20x^2)(1+10x+20x^2)}{d^2},
 \qquad W^2=P.
\]
Regard $T$ as a formal series in $t$ using $q_*$. Set $D=(t/t')d/dx$ on functions of $x$ and put
\[
 H=E_2/T,\qquad H_0=C_6/B+3W(DB)/B,\qquad h_T=DT/T .
\]
For clarity, the Ramanujan identities used here follow by differentiating the transformation laws. Write $j_\gamma=c\tau+d_\gamma$ and $\lambda=c/(2\pi i j_\gamma)$ for the lower row $(c,d_\gamma)$ of a level-one matrix $\gamma$. The product for $\Delta$ gives $\partial\log\Delta=E_2$, so
\[
 \frac{E_2(\gamma\tau)}{j_\gamma^2}=E_2+12\lambda,\qquad
 \frac{(\partial E_2)(\gamma\tau)}{j_\gamma^4}
   =\partial E_2+2\lambda E_2+12\lambda^2,
 \qquad
 \frac{(\partial E_4)(\gamma\tau)}{j_\gamma^6}
   =\partial E_4+4\lambda E_4 .
\]
Indeed $\partial\lambda=-\lambda^2$ and $d(\gamma\tau)/d\tau=j_\gamma^{-2}$. Thus $E_2^2-12\partial E_2$ and $E_2E_4-3\partial E_4$ are holomorphic modular forms of weights four and six with constant term one. They equal $E_4,E_6$, respectively, since these spaces are one-dimensional. As $\partial=TW D$ on functions expressed in $t$, logarithmic differentiation of $E_4=T^2B$ and division of $E_2$ by $T$ now give
\[
          h_T=(H-H_0)/(6W),\qquad DH=(H^2-B)/(12W)-Hh_T.
\]
Hence
\begin{align*}
 J(T)/T^2&=P(2Dh_T+h_T^2)+(DP)h_T+A\\
         &=(H_0^2-B)/36-W(DH_0)/3+A=0.
\end{align*}
The last equality is a rational identity in $x$. To verify it, use
\[
 d^2 H_0=1-22x-492x^2-2560x^3-4000x^4
\]
and clear denominators, as in \texttt{fibre.py}. Thus $\mathcal L(D)T=0$. The constant term is one, so the same recurrence as for $F$ gives $T=F(t(q))$. As $W(0)=1$, the equality $W^2=P$ fixes the sign of $\sqrt P$ at the cusp. Inverting the logarithmic derivative of $t$ now gives
\[
 D\log q_*=\frac1{\partial\log t}=\frac1{F\sqrt P}=D\log\qs.
\]
Both inverse series start with $t$, so $q_*=\qs$ and the two forward parameters coincide. This argument uses only the equation $\mathcal L(D)F=0$ proved by elimination in Lemma~\ref{jets}.

\begin{lemma}[The fibre at minus one half]\label{cm}
For either root $x_0$ of $g=40x^2+12x+1$ take $\alpha$ in the upper half-plane above it. Then
\[
 t(\alpha)=t_0,\quad r(\alpha)=1/512,\quad j(\alpha)=1728,\qquad
 \left.\frac{\partial\log T-1/(2\pi\operatorname{Im}\tau)}
            {\partial\log t}\right|_{\alpha}=-\frac23 .
\]
For $p\equiv1\bmod4$ choose $x_0$ integral under an embedding into $\mathbb Q_p$. Then $x_0$, $1+4x_0$, $1+5x_0$, $d(x_0)$, $t'(x_0)$, $r'(x_0)$ and $R(x_0)$ are units, where primes denote differentiation in $x$.
\end{lemma}
\begin{proof}
Since $\gcd(g,d)=1$, the factorization $2d^2(t+1/2)=(10x^2+6x+1)g$ and \eqref{coord} give the values of $t,r$. The point is interior since $r$ is neither zero nor infinite. For $B=E_4/T^2$ substitution gives, as in \cite[\S6.3, after (F9)]{pm},
\[
 d^3B=1+260x+6400x^2+64000x^3+
           320000x^4+800000x^5+800000x^6.
\]
Since $\alpha$ is equivalent to $i$, the weight-two completion $E_2-3/(\pi\operatorname{Im}\tau)$ and $E_6$ vanish at $\alpha$. By $\partial\log E_4=(E_2-E_6/E_4)/3$ the desired logarithmic derivative is $-D\log B/2$. Reduction modulo $g$ gives $3tB'-4t'B=0$ and $t'B\ne0$ at the point.

The roots are $(-3\pm i)/20$. At five the reduced linear equation gives a unique integral root $x_0\equiv2$, and otherwise both are integral under the chosen embedding. Modulo $g$ one has
\[
 d=(4x+1)/2,\quad 1+30x+100x^2=-3/2,\quad
 t'=6(40x+7),\quad r'=-3(80x+9)/128 .
\]
At five the unit assertions follow by substitution. For $p>5$ the norms of $x_0$, $1+4x_0$, $1+5x_0$ have prime support in $2,5$; those of $40x_0+7$ and $80x_0+9$ are $5,25$, respectively. This proves the assertions.
\end{proof}

\subsection{An algebraic branch and its derivative}
We give the details of the passage from formal series to the ordinary point. Specialization of the power series $F$ at a unit is not used.

\begin{lemma}[Ordinary lift]\label{lift}
Suppose $p\equiv1\bmod4$ and $p=a^2+4b^2$. Choose the sign of $b$ such that $\varpi=a+2bi$ is a $p$-adic unit. There is a coefficient algebra as in Proposition~\ref{forms} admitting specialization at $x_0$ of Lemma~\ref{cm}, in which the canonical quantities have values
\begin{equation}\label{cmvalues}
             s=t_0,\qquad \Psi=\varpi^2,\qquad
       \rho=p/\varpi^2,\qquad 3D\Psi+2\Psi=2p .
\end{equation}
\end{lemma}
\begin{proof}
Fix the embedding of $\mathbb Q(i)$ into $\mathbb Q_p$ used in Lemma~\ref{cm}. Use the $p$-adic completion $\mathcal O$ of $\Zp[x]$ localized by all polynomials with unit values at both $0,x_0$. Expansion at zero is injective modulo $p$ by clearing denominators, and hence injective on the completion. The coordinate $t$ is also a formal parameter at zero. An element whose reduction has nonzero values at the two points is a unit by geometric inversion. Differentiation $D=(t/t')d/dx$ preserves the ring since $t'(0)=1$ and $t'(x_0)$ is a unit. If an element has expansion divisible by $x^k$ in $\Zp[[x]]$, division by $x^k$ stays in $\mathcal O$. Indeed at each precision clear a denominator that is a unit at zero and cancel the power from the numerator. These divisions are compatible at all precisions. Evaluation at $x_0$ extends continuously from the localization. Derivatives will always be taken before evaluation.

Use the $p+1$ determinant-$p$ representatives $\gamma$ taking $\tau$ to $p\tau$ and $(\tau+j)/p$, $0\le j<p$, with integral upper triangular matrices. Write $(c_\gamma,d_\gamma)$ for their lower rows and set
\[
 h_\gamma=\frac{U(\gamma\tau)}{(c_\gamma\tau+d_\gamma)^2U(\tau)},
 \qquad r_\gamma=r(\gamma\tau).
\]
Following the Hecke product of \cite[Proposition 5.1]{beukers}, introduce also a weighted polynomial:
\begin{align*}
 \mathcal P(Z)&=p^{2p}\prod_\gamma(Zh_\gamma-1),\\
 \mathcal B(Z)&=p^{2p}\sum_\gamma r_\gamma h_\gamma
                                      \prod_{\beta\ne\gamma}(Zh_\beta-1).
\end{align*}
Their coefficients belong to $\Zp[r,(1+64r)^{-1}]$. Here are the details. The pairs are unchanged by left multiplication by $\Gamma_0(2)$, and right multiplication permutes the left cosets because the lower left entries remain even. Indeed ordinary row reduction at determinant $p$ gives the indicated representatives and the left multipliers have even lower left entries by reduction modulo two. More precisely, if $L$ has even lower left entry and $L=A\gamma$ by row reduction with $A\in\mathrm{SL}_2(\mathbb Z)$, then $A=L\gamma^{-1}$ is upper triangular modulo two since $p$ is odd. This applies to every product of a representative with an element of $\Gamma_0(2)$ on the right. Applying the same argument to its inverse proves that the action is a permutation. Thus the coefficients are functions on the $r$-line. Their poles can occur only at the zero of $U$ or at the cusp $r=\infty$, as each representative takes the other cusp at infinity in the $\tau$-plane to that same cusp. In the $q$-expansion,
\[
 h_\infty=U(q^p)/U(q),\qquad
 p^2h_j=U(\zeta_p^j q^{1/p})/U(q)
\]
where $\zeta_p$ is a primitive $p$th root. The factor $p^{2p}$ clears the denominators. The sums are invariant under the cyclotomic Galois action and under $q^{1/p}\mapsto\zeta_p q^{1/p}$. They have $p$-integral expansions, also in $r=q+\cdots$. Clearing the pole at $-1/64$ now proves the coefficient assertion.

In particular these coefficients belong to $\mathcal O$ since $1+64r(x_0)=9/8$. Write $B_*$ for the top coefficient of $\mathcal P$ and $-A_*$ for the next. The expansion gives
\[
 B_*\equiv1\bmod p,\qquad
 \mathcal P(Z)\equiv B_* Z^{p+1}-A_*Z^p\pmod {p^2}.
\]
Indeed a term missing one of the $p$ factors indexed by $j$ has a factor $p^2$. In the residue field at $1-\zeta_p$ the numerator of the leading product is
\[
 U(q^p)\prod_{j=0}^{p-1}U(\zeta_p^j q^{1/p})
 \equiv U(q)^p\,U(q^{1/p})^p=U(q)^{p+1}.
\]
Dividing by $U(q)^{p+1}$ gives one. Since the coefficients are rational and $p$-integral, the reduction of this product is one modulo $p$ in the ring over $\Zp$.

At $x_0$ we exhibit a unit root. The lattice $\mathbb Z\alpha+\mathbb Z$ is stable under $i$ since $j(\alpha)=1728$. Thus multiplication by $\varpi$ gives a matrix $M$ with
\[
 M(\alpha,1)^t=\varpi(\alpha,1)^t,\qquad \det M=p
\]
and even lower left entry. Indeed multiplication by $i$ acts by an integral matrix on this lattice, so multiplication by $a+2bi$ is scalar modulo two. The real determinant is the norm $a^2+4b^2=p$. Use $M$ as one representative. Its $h_M$ is $\varpi^{-2}$, so $Z=\varpi^2$ is a unit root. In particular $A_*(x_0)$ is a unit. The same is true at zero by the expansions, since the root there is one. The derivative $\mathcal P_Z$ at the nonzero root modulo $p$ is $B_* Z^p$ modulo $p$. Hensel lifting from $Z=A_*/B_*$ therefore gives a unique unit root $Z$ in $\mathcal O$, specializing to $\varpi^2$. Its formal expansion is $U(q)/U(q^p)$ by the same simple-root identity. Put
\[
                          \widehat r=\frac{\mathcal B(Z)}{\mathcal P_Z(Z)}.
\]
At a simple root precisely one factor vanishes, so the quotient selects its $r_\gamma$. Thus its expansion is $r(q^p)$ and its specialization is $r(x_0)$. In detail, at that root every summand except the one indexed by $M$ contains $Zh_M-1$. The surviving factor in $\mathcal P_Z$ is $p^{2p} h_M\prod_{\gamma\ne M}(Zh_\gamma-1)$, and that in $\mathcal B$ differs by exactly $r_M$.

Lift $\widehat x\equiv x^p\bmod p$ from $r(\widehat x)=\widehat r$. The reduced identity follows by Frobenius on series at zero, and $r'(x^p)$ is a unit at both points by Lemma~\ref{cm}. Hence $\widehat x$ exists in $\mathcal O$ by Hensel's lemma after clearing the unit denominator in \eqref{coord}. Its formal expansion is $x(q^p)$ and its specialization is $x_0$ since $x_0^p\equiv x_0$. Put
\[
           s=t(\widehat x),\qquad
           \Psi=Z R(x)/R(\widehat x).
\]
Here $t(\widehat x)$ uses the rational formula in $x$. The resulting expansions are precisely the canonical ones. Moreover $s/t^p$ is in $1+p\mathcal O$ by the cancellation property at zero and injectivity modulo $p$. Thus $\rho=p+D\log(s/t^p)$ belongs to $\mathcal O$. The required denominators $1-16s,1+4s$ have values $9,-1$ at the specialization. The square root in Proposition~\ref{forms} is the Hensel lift of $(1+4t)^{(p-1)/2}$, and its specialization is one since $p\equiv1\bmod4$.

For the derivatives we may compute on the complex branch indexed by $M$. This use of a complex coordinate is justified algebraically. The coefficients of $\mathcal P,\mathcal B$ are rational functions over $\mathbb Q$ by the same expansion argument, since their series have rational coefficients before completion. At the point, $\mathcal P_Z$ and $r'(x_0)$ are nonzero. Differentiating the defining identities determines the derivatives of $Z,\widehat r,\widehat x$ by field operations from their values. The complex and $p$-adic branches have the same algebraic values, so they give the same algebraic derivatives. On the complex branch, if $(c,d')$ is the lower row of $M$, we have locally
\[
      s=t(M\tau),\qquad \Psi=(c\tau+d')^2 T(\tau)/T(M\tau).
\]
Indeed $x(M\tau)$ is the unique local inverse through $x_0$ for the equation defining $\widehat x$. The derivative of the fractional linear map at $\alpha$ is $p/\varpi^2$, which gives $\rho=p/\varpi^2$ by the chain rule since $M\alpha=\alpha$. More explicitly,
\[
 (\partial\log\Psi)(\alpha)
 =\frac{c}{\pi i(c\alpha+d')}+
 \left(1-\frac{p}{\varpi^2}\right)(\partial\log T)(\alpha).
\]
Since
$1-p/\varpi^2=2ic\,\operatorname{Im}(\alpha)/(c\alpha+d')$,
\[
 D\log\Psi=(1-p/\varpi^2)
    \frac{\partial\log T-1/(2\pi\operatorname{Im}\alpha)}
         {\partial\log t}
\]
at the point. Lemma~\ref{cm} gives the last formula of \eqref{cmvalues}. No good-reduction assumption for a level divisible by five has entered this construction.
\end{proof}

\section{The two normalizations}\label{terminal}
\begin{proof}[Proof of Theorem~\ref{main}]\phantomsection\label{end}
At $t=t_0$ choose the lift of Lemma~\ref{lift}. Since it fixes $t_0$, specializing Proposition~\ref{forms} gives
\[
 \Th_{t_0,t_0} X\sim_{t_0} pX,\qquad
 \Th_{t_0,t_0}(3u+2)\sim_{t_0} 3\Psi\rho u+3D\Psi+2\Psi=p(3u+2).
\]
The relation holds with quotients in $p^2\RR$. Applying Lemmas~\ref{blocks} and \ref{bd}, then \eqref{reflection}, proves \eqref{minus}.

For $D_1(n)=W_1(pn)-p(p/5)W_1(n)$ Theorem~\ref{moment} and $W_1(n)=2L_1(n)$ give
\[
                          D_1(n)\in p^2n^2\Zp
\]
including at five by the final assertion of that theorem. The factor $n+1$ can have arbitrarily large $p$-adic valuation. To recover it, we isolate the final base-$p$ digit in a positive triangle. We show
\begin{equation}\label{ter}
 D_1(p^r m)-D_1(p^r m-1)\equiv0\pmod {p^{r+2}}
                 \quad (m\ge1,\ r\ge0).
\end{equation}
Use $W_1(0)=0$. Here use the positive upper row $u\ge0$ and $X=2v-u$. Put
\[
 \Lambda_a G=\sum_{v=0}^a\binom av^4 G(a,2v-a),\qquad
 \Pi G(u,X)=\tfrac12(G(u,X)+G(u,-X)).
\]
Then $\Lambda_a\Pi=\Lambda_a$. Put $w=3u+2$ and $V=\Pi\Th_{1,1}w-p(p/5)w$. By \eqref{digit} each $\Lambda_a V=D_1(a+1)-D_1(a)$, since the excess lower digits in the positive triangle have $v=a$ and vanish exactly. By Lemma~\ref{blocks}, $V$ is affine modulo $p^2$ and at most quadratic modulo $p^3$ (degrees $d\ge3$ have integral valuation at least $\lceil1+d/2\rceil$). Its affine part is a combination of $1,u$ by symmetry. Write $V\equiv A+Bu\bmod p^2$. The already established bound for $D_1$ and $D_1(0)=0$ give
\[
 \begin{pmatrix}1&0\\2&2\end{pmatrix}
 \binom{A}{B}\equiv
 \binom{D_1(1)-D_1(0)}{D_1(2)-D_1(1)}
 \equiv\binom00\pmod{p^2}.
\]
Indeed row $1$ has the two binomial coefficients $1,1$. The determinant is a unit, so $V\in p^2\RR$.

Let $\mathcal E$ use only the digit $i=p-1$ in \eqref{T}, with $t=s=1$. Then $\Lambda_a\mathcal E G=\Lambda_{pa+p-1}G$. For any restricted integral $G$, $\mathcal E G$ is affine modulo $p^2$ by expanding its translated inputs in $pu,pX$ and the digit factors in \eqref{digit}. If $G$ has degree at most two modulo $p$, then
\[
 \mathcal E G\equiv\sum_{j=0}^{p-1}G(p-1,2j-p+1)=0\pmod p
\]
by the power sums and $\binom{p-1}j^4\equiv1\bmod p$. Thus $\mathcal E G/p$ is integral and again has degree at most two modulo $p$. Let $G_0=V/p^2$ and $G_{i+1}=\mathcal E G_i/p$. Induction gives integral $G_i$ of degree at most two modulo $p$. The identity $\Lambda_a\mathcal E=\Lambda_{p(a+1)-1}$ now yields
\begin{align*}
 D_1(p^rm)-D_1(p^rm-1)
 &=\Lambda_{p^rm-1}V=\Lambda_{m-1}\mathcal E^r V\\
 &=p^{r+2}\Lambda_{m-1}G_r.
\end{align*}
This proves \eqref{ter}. If $p^r\Vert n+1$ with $r\ge1$, take $m=(n+1)/p^r$. The two terms in
$D_1(n)=D_1(n+1)-[D_1(n+1)-D_1(n)]$
have valuations at least $2r+2$ and $r+2$, respectively. Since $p\nmid n$, this gives precisely the required lower bound. When $p\nmid n+1$, the original square bound suffices. This proves Theorem~\ref{main}.
\end{proof}

\section{The prime sums}
\begin{proof}[Proof of Theorem~\ref{second}]\phantomsection\label{pB}
First take $p\equiv1\bmod4$. For completeness, since $-1$ is a square modulo $p$, $p$ divides a product $(c+i)(c-i)$ in the Gaussian integers for some $c\in\mathbb Z$, without dividing either factor. The ring $\mathbb Z[i]$ is Euclidean for the norm by rounding both coordinates, so $p$ is reducible there. A proper factor has norm $p$, and the two coordinates have opposite parities. This gives $p=a^2+4b^2$ as in Lemma~\ref{lift}. The constant input in Proposition~\ref{forms} gives $\Th_{t_0,t_0}1\sim_{t_0}\varpi^2$. By \eqref{reflection}, Lemmas~\ref{blocks} and \ref{bd} at $N=1$,
\[
          \sum_{k<p} S_k(-2)\equiv\varpi^2\pmod {p^2}.
\]
Since $\varpi^2+\bar\varpi^2=4a^2-2p$ and $\varpi^2\bar\varpi^2=p^2$, this gives the desired value even at five.

For $p\equiv3\bmod4$, direct summation gives zero modulo nine at three. Henceforth $p\ge7$. Put
\[
 f(t)=\sum_{m<p} S_m(1)t^m,\qquad
 a(t)=4\sum_{m<p}t^m\sum_{j=0}^m\binom mj^4(H_m-H_{m-j}),
 \qquad H_m=\sum_{j=1}^m1/j.
\]
We now use the displacement in the upper binomial argument. Since
$\binom{m-p}j^4=K_{m,j}(-p,0)$, use the ordinary linear expansion
\[
 K_{m,j}(\epsilon,0)
 =\binom mj^4\left(1+4\epsilon(H_m-H_{m-j})+O(\epsilon^2)\right).
\]
This follows by multiplying $(1+\epsilon/\ell)^4$ for $m-j<\ell\le m$. All denominators are units because $m<p$. Substitution of $\epsilon=-p$ in the reflected triangle gives
\begin{equation}\label{inert}
 \sum_{k<p}S_k(-2)\equiv (-2)^{p-1}\big(f(t_0)-p a(t_0)\big)\pmod {p^2}.
\end{equation}
Let $P=1-12t-64t^2$. The two relations needed are
\begin{align}
 f(Da+f)-aDf&\equiv f P^{(p-1)/2}\pmod p,\label{wr}\\
 J(f):=P(2fD^2 f-(Df)^2)+(DP)fDf+(-4t-60t^2)f^2
                      &\equiv0\pmod {p^2}.\label{J}
\end{align}
To see \eqref{wr}, recover the reduction modulo $p^2$ of the formal identity of \cite[(F11)]{pm},
$F(t)/F(s)\equiv f(t)\bmod p^2$, $s=t(\qs(t)^p)$. Indeed apply Proposition~\ref{forms} over $\Zp[[t]]$, where $s/t^p\in1+p\Zp[[t]]$ by Frobenius, and evaluate the constant-input identity at $u=X=0$. Its left side is $f(t)$ by \eqref{digit} and its error is in $p^2\Zp[[t]]$. On the other hand the positive blocks \eqref{digit} without reflection give
\[
             F(t)\equiv f(t)F(t^p)+p a(t)(DF)(t^p)\pmod {p^2}.
\]
Indeed for $i\ge j$ the linear term in the lower shift vanishes on summing by $j\leftrightarrow i-j$, whereas the upper shift contributes $pu[t^i]a$. Borrows contribute zero at this precision and the common unit $C$ is one modulo $p^2$. Comparing with the expansion of $f(t)F(s)$ and cancelling $(DF)(t^p)$ after division by $p$ gives $s/t^p\equiv1+p a/f\bmod p^2$, since the first coefficient of $DF$ is two. Logarithmic differentiation with $\partial\log t=T\sqrt P$ gives
\[
 1+D(a/f)\equiv\frac{D\log s}{p}
     \equiv \frac{P(t)^{(p-1)/2}}{f(t)}\pmod p,
\]
proving \eqref{wr}. Here the last equality follows by writing
\[
 \frac{D\log s}{p}
 =\frac{F(s)\sqrt{P(s)}}{F(t)\sqrt{P(t)}}
 \equiv\frac{P(t)^{(p-1)/2}}{f(t)}\pmod p,
\]
since $s\equiv t^p\bmod p$ and $\sqrt{P(t^p)}\equiv(\sqrt{P(t)})^p\bmod p$ for the root with constant coefficient one. This calculation is made at the cusp. After multiplication by $f^2$, \eqref{wr} is a polynomial congruence and can be evaluated even where $f$ vanishes modulo $p$.

For \eqref{J}, direct differentiation gives $DJ(f)=2f\mathcal L(D)f$, and hence $J(F)=0$. The boundary in $\mathcal L(D)f$ is
\[
     -p^3S_p(1)t^p-(64p^3-4p)S_{p-1}(1)t^{p+1}.
\]
As $S_{p-1}(1)\equiv0\bmod p$, the derivative of $J(f)$ vanishes modulo $p^2$. The constant coefficient vanishes. Only degrees $p,2p$ require inspection. At $p$ comparison with $J(F)$ gives $-2p^2 S_p(1)$ and at $2p$ each term contains $S_{p-1}(1)^2$. This proves \eqref{J}.

To see that $f(t_0)\equiv0\bmod p$, use the classical level-one Eisenstein congruence $E_{p-1}\equiv1\bmod p$. For a direct verification, the recurrence
\[
 (n+1)B_n=-\sum_{j=0}^{n-1}\binom{n+1}{j}B_j\quad(n\ge1)
\]
shows successively that $B_0,\ldots,B_{p-2}$ are $p$-integral. At $n=p-1$ only $j=0$ survives modulo $p$, so $pB_{p-1}\equiv-1\bmod p$. Thus every positive Fourier coefficient in the displayed normalization of $E_{p-1}$ is divisible by $p$. The form is a polynomial in $E_4,E_6$ with $p$-integral coefficients. Indeed the integral triangular basis with leading terms $q^m$ is obtained by multiplying $\Delta^m$ by a monomial in $E_4,E_6$ of remaining weight and using $\Delta=(E_4^3-E_6^2)/1728$. The series identity
\[
             f(t(x))\equiv E_{p-1}^2/T^{p-1}\pmod p
\]
follows from $F(t)/F(s)\equiv f(t)$ and $T(q^p)\equiv T(q)^p$. Both sides are rational functions of $x$ since the right is a polynomial in $E_4/T^2,E_6/T^3$ by weight. The displayed formulas for $B,C_6$ simplify to rational functions with denominators dividing powers of $d$, and $\operatorname{Res}_x(g,d)=80$, so reduction at $x_0$ is legitimate over the residue extension. Every monomial of weight $p-1\equiv2\bmod4$ contains $E_6$, which vanishes there by Lemma~\ref{cm}. This gives the required zero.

Since $P(t_0)=-9$ is a unit, \eqref{J} forces $Df(t_0)=0\bmod p$. A zero of order $3\le m<p$ is impossible by the lowest term in $\mathcal L(D)f$ modulo $p$, with leading multiplier $t_0^3 P(t_0)m(m-1)(m-2)$. Thus $D^2 f(t_0)$ is a unit and only $2P fD^2 f$ in \eqref{J} can have valuation one. It follows that $f(t_0)\equiv0\bmod p^2$. The coefficient of $t-t_0$ in \eqref{wr} is now $-a(t_0)D^2f(t_0)/t_0$ on the left and zero on the right. Hence $a(t_0)=0\bmod p$. Equation \eqref{inert} proves \eqref{unw}.

We finish with the input at $z=1$ from \cite[\S\S6.3--6.5]{pm}. Here $p>5$. Quadratic reciprocity gives
$(-15/p)=(p/3)(p/5)$, so the split classes are $1,2,4,8$ modulo $15$.

For clarity, the two representations of split primes follow by a short reduction. Choose $r^2\equiv-15\bmod p$. The primitive positive definite form
\[
     pX^2+2rXY+\frac{r^2+15}{p}Y^2
\]
represents $p$ and has discriminant $-60$. Choose a vector of least positive value as first basis vector. It is primitive by minimality, hence extends to an integral basis by B\'ezout's identity. Adding an integral multiple of the first vector to the second makes the new coefficients $[A,B,C]$ satisfy $|B|\le A\le C$. Thus $3A^2\le4AC-B^2=60$, so $1\le A\le4$. Testing even $B$ with $|B|\le A$ in $C=(B^2+60)/(4A)$ leaves $[1,0,15]$ and $[3,0,5]$ after removing the imprimitive possibilities $[2,\pm2,8]$ and $[4,\pm2,4]$. An integral basis change preserves primitivity and the represented values. Reducing the first form modulo three gives $p\equiv1$, and reducing the second gives $p\equiv2$. This separates the two pairs of split classes in \eqref{old}.

The earlier modular evaluation identifies the sum modulo $p^2$ with the unit among the two conjugates of the corresponding expression
\[
 \lambda_1=(a+b\sqrt{-15})^2,\qquad
 \lambda_2=(3a+b\sqrt{-15})^2/3 .
\]
The products with their conjugates are $(a^2+15b^2)^2$ and $(3a^2+5b^2)^2$, respectively. In each case the product is $p^2$, so the conjugate of the unit vanishes modulo $p^2$. The traces are
\begin{align*}
 \lambda_1+\bar\lambda_1&=2(a^2-15b^2)=4a^2-2p,\\
 \lambda_2+\bar\lambda_2&=2(3a^2-5b^2)=12a^2-2p .
\end{align*}
For the remaining four classes the inert calculation in \cite[\S6.5, (F13)]{pm} gives zero modulo $p^2$. In that notation $f(1)$ is precisely the sum in \eqref{old}. On the inert fibre the earlier argument gives $f(1)\equiv (Df)(1)\equiv0\bmod p$ and $C=(P D^2 f)(1)$ a unit by \cite[(F7), (F10) and (F12)]{pm}. To track the final precision, the polynomial called $u$ in \cite[(F13)]{pm} equals $f$ modulo $p^2$, so that identity gives $J(f)(1)\equiv0\bmod p^2$. In our notation
\[
 J(f)(1)=2Cf(1)-P(1)(Df)(1)^2+(DP)(1)f(1)(Df)(1)+A(1)f(1)^2.
\]
Every term after the first belongs to $p^2\Zp$. Since $2C$ is a unit this gives the claimed precision. This proves \eqref{old} and completes Theorem~\ref{second}.
\end{proof}

\section{A ramified coordinate at the inert primes}\label{ram}
We now prove the extra dilation in Theorem~\ref{extra}. All primes in this section satisfy $p\equiv3\bmod4$, $p\ge7$. The split construction cannot be transferred directly, because $f(t_0)=0\bmod p$. Instead we compare two matrices of periods at the cusp. The second matrix uses the coordinate $w=1/j$. Its ramification separates an odd row at $t_0$. We first determine that row up to sign, then determine the sign by a calculation modulo $p^2$.

\subsection{A matrix with an integral specialization}
All coefficient rings in the argument are $p$-adic completions of localizations of polynomial rings over unramified integer rings. Power series in a displacement $z$ are taken modulo $z^3$. For a series $c_0+c_1z+c_2z^2$ write $[\,\cdot\,]$ for its row of coefficients. Define the matrix
\[
  V(t)=\left([D^i(F(t)\qs(t)^z)]\right)_{i=0,1,2},\qquad
  P_p=\operatorname{diag}(1,p,p^2).
\]
Here $\qs^z$ means $1+z\log\qs+z^2(\log\qs)^2/2$, with a formal logarithm at the cusp. The leading matrix at $t=0$, keeping $\log t$ formal, is upper triangular with entries one on the diagonal. Thus $V$ is invertible. We allow a lift $s=s(t)$ with $s/t^p\in1+p\mathcal O$ and constant term one in that ratio, where $1+4s,1-16s$ are units. The specific choice is made below.

\begin{lemma}\label{isometry}
There is a matrix $A_F$ over $\mathcal O$ satisfying
\begin{align}
  \Th_{t,s}u^i&\sim_s\sum_{j=0}^2(A_F)_{ij}u^j\quad (0\le i\le2),\label{rrow}\\
 V(t)P_p&=A_F V(s),\qquad
 A_F^{\mathsf t}N(t)A_F=p^2 N(s),\label{rquad}\\
 N(t)&=\begin{pmatrix}
 -4t-60t^2& DP/2 & P\\ DP/2&-P&0\\P&0&0
 \end{pmatrix},\qquad P=1-12t-64t^2.\nonumber
\end{align}
The relation $\sim_s$ retains the two quotient factors $p^2$ as in Proposition~\ref{forms}.
\end{lemma}
\begin{proof}
For the extra input $u^2$, the translated polynomial $(pu+i)^2$ has linear coefficients divisible by $p$ and quadratic coefficient divisible by $p^2$. Thus the proof of Lemma~\ref{blocks} applies verbatim to its coefficient bounds. By reflection $v\mapsto m-v$ in the positive triangle the antisymmetric test of each input vanishes. More explicitly, \eqref{jetsT} gives a zero $\delta$-coefficient at $\epsilon=0$, since each original $u^i$ is independent of the lower index. Hence the remainder in $X$ vanishes. In Lemma~\ref{division} the coefficient of $X^2$ belongs to $p^2\mathcal O$, since all terms of degree at least two have that divisibility and $5$ is a unit. Use
\[
 \J_{+,s}1=\tfrac52 X^2+\tfrac12(1-16s)u^2-14su-6s
\]
to replace that last quadratic by a polynomial in $u$. This gives \eqref{rrow}. Apply the symmetric test and multiply by $s^z$. The factor on the right of \eqref{jetsT} gives $s^z(t^p/s)^z=t^{pz}$. Since multiplication by $u$ on the shifted period corresponds to $D+z$, this yields the first matrix identity in \eqref{rquad}.

For two solutions $Y_1,Y_2$ of $\mathcal L(D)Y=0$, polarization of $DJ(Y)=2Y\mathcal L(D)Y$ shows that
$(Y_1,DY_1,D^2Y_1)N(t)(Y_2,DY_2,D^2Y_2)^{\mathsf t}$ is constant. The three columns of $V$ are solutions with their derivatives by Lemma~\ref{jets}. Their leading functions are $1,\log t,(\log t)^2/2$. Evaluation of the pairing on these leading functions yields
\[
 V(t)^{\mathsf t}N(t)V(t)=
 \begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix}=N_0 .
\]
Indeed $D$ kills no nonconstant polynomial in $\log t$ in characteristic zero. Since $P_p N_0 P_p=p^2 N_0$, the second identity of \eqref{rquad} follows by multiplying out and cancelling $V(s)$ and its transpose. The result has no formal logarithms, hence holds in the coefficient ring by injectivity at the cusp.
\end{proof}

\subsection{A second matrix at level one}
Let $\theta=w\,d/dw$, let $q_1(w)$ invert $w(q)=1/j(q)$ at the cusp, and define
\[
 H(w)=\sum_{m\ge0}\frac{(6m)!}{(3m)!\,m!^3}w^m,\qquad
 V_1(w)=\left([\theta^i(H(w)q_1(w)^z)]\right)_{i=0,1,2}.
\]
We verify explicitly the period calculation behind \cite[\S9.4]{beukers}. Put
\[
 \mathcal L_1(\theta)=\theta^3-24w(6\theta+1)(2\theta+1)(6\theta+5),\qquad
 P_1=1-1728w,\qquad A_1=-240w.
\]
Use $J_1$ obtained from $J$ by replacing $P,A,D$ with $P_1,A_1,\theta$. The coefficients of $\theta^3,\theta^2,\theta,1$ in $\mathcal L_1$ are $P_1,3\theta P_1/2,A_1+\theta^2P_1/2,\theta A_1/2$. This gives $\theta J_1(Y)=2Y\mathcal L_1(\theta)Y$.
For $Y=\sqrt{E_4}$ with constant term one set $Y_0=E_2/Y$ and $V_0=E_6/Y^3$. The identities for $E_2,E_4$ and $\partial\log\Delta=E_2$ give
\[
 \partial\log w=YV_0,\quad V_0^2=P_1,\qquad
 h=\theta\log Y=(Y_0-V_0)/(6V_0),\quad
 \theta Y_0=(Y_0^2-1)/(12V_0)-Y_0h.
\]
Thus
\[
 J_1(Y)/Y^2=P_1(2\theta h+h^2)+(\theta P_1)h+A_1
    =(V_0^2-1)/36-V_0\theta V_0/3-240w=0 .
\]
In the last step the coefficients of $w$ are $-48,288,-240$. This proves $\mathcal L_1Y=0$. The coefficient recurrence has ratio $24(6m+1)(2m+1)(6m+5)/(m+1)^3$ at the step from $m$ to $m+1$, so $Y=H(w(q))$. We have $\theta\log q_1=1/(H\sqrt{P_1})$. The product rule proved in Lemma~\ref{jets} uses only the displayed form of the coefficients and the quadratic identity. Applying it here shows that
\begin{equation}\label{shiftH}
 \sum_{m\ge0}\frac{(1+6z)_{6m}}{(1+3z)_{3m}(1+z)_m^3}w^m
   = H(w)\,(q_1(w)/w)^z\pmod{z^3}.
\end{equation}
Indeed both sides have initial term one and solve the equation with $\theta$ replaced by $\theta+z$. The recurrence is invertible at every positive index.

Set
\[
 \Delta_p(w)=1728w^p+(1-1728w)^p,\quad
 w'=\frac{w^p}{\Delta_p(w)},\qquad
 1-1728w'=\frac{(1-1728w)^p}{\Delta_p(w)} .
\]
Here $\Delta_p\equiv1\bmod p$. A prime on $w$ or on a coordinate such as $x$ will denote a lift. Derivatives of functions in these coordinates will be indicated separately. The ratio $w'/w^p$ has constant term one, so formal logarithms at the cusp have the same normalization as before.

\begin{lemma}\label{levelone}
Over the $p$-adic completion of $\Zp[w,(1-1728w)^{-1}]$ there is a matrix $A_1^*$ satisfying
\[
                    V_1(w)P_p=A_1^* V_1(w').
\]
\end{lemma}
\begin{proof}
For a restricted series in one variable $u$ put
\[
 \mathcal I Q=u^3Q(u)-24w'(6u+1)(2u+1)(6u+5)Q(u+1).
\]
Test a function by summing its values at $m+z$ with the coefficients of $(w')^m$ on the left of \eqref{shiftH}. The recurrence cancels consecutive terms of $\mathcal I Q$, leaving $z^3 Q(z)=0$ at the initial term. Every polynomial reduces to one of degree at most two modulo this operator, since the leading coefficient on $Q=u^a$ is $1-1728w'$, a unit here. The reduction uses only integral operations, so it extends to restricted series by convergence.

Put
\[
 C_1(u)=\exp(F_0(6u)-F_0(3u)-3F_0(u)).
\]
The one-digit transformation used before reduction is
\[
 G\longmapsto (w^p/w')^u C_1(u)
     \sum_{i=0}^{p-1}w^i\,
     \frac{8^i\prod_{b=1}^{3i}(6pu+2b-1)}{(1+pu)_i^3}\,G(pu+i).
\]
All factors are restricted and integral. In the incomplete numerator the even factors of $(1+6pu)_{6i}$ cancel the denominator $(1+3pu)_{3i}$ up to $2^{3i}$. In the complete products at indices $6pm,3pm,pm$, the factors divisible by $p$ give exactly the coefficient at $m$ in \eqref{shiftH}. Indeed the power of $p$ is $6m-3m-3m=0$ and the factors for the numerator become $1+6z,\ldots,6m+6z$, and correspondingly for the two denominators. Each complete unit block supplies a factor $(p-1)!$, with the same cancellation of exponents. The products of the other factors give $C_1(m+z)/C_1(z)$ by the difference equation in Lemma~\ref{blocks}. The constant and linear terms of $\log C_1$ vanish by cancellation, and its quadratic term by oddness of $F_0$. Thus $C_1(z)=1\bmod z^3$. This proves the analogue of \eqref{jetsT}, with the scalar $(w^p/w')^z$. Reduce the three inputs $1,u,u^2$ and multiply the tests by $(w')^z$ to obtain the asserted matrix formula.
\end{proof}

\subsection{Lifting the two sheets}
Put $x_1=\bar x_0$, where the bar denotes conjugation in $\mathbb Q(i)$. The points $x_0,x_1$ are the two roots of $g$ in Lemma~\ref{cm}. Work over the integers of the unramified quadratic extension of $\mathbb Q_p$. All unit assertions in that lemma hold for both roots, by the same norms for $p>5$. In particular $x_1\equiv x_0^p\bmod p$. Complete the ring of polynomials in $x$ localized at the simultaneous units at $0,x_0$ as in Lemma~\ref{lift}. Define
\[
 w=w(x)=\frac{r(x)}{(1+256r(x))^3},\qquad
 b(x)=1-512r(x),\qquad e(x)=\frac{1+64r(x)}{(1+256r(x))^3}.
\]
Then $1-1728w=b^2e$ by the factorization of $j-1728$. We choose a lift $x'$ such that $w(x')=w'$ by solving for $x',c$:
\begin{equation}\label{liftpair}
 b(x')=b(x)^p c,\qquad c^2e(x')=e(x)^p/\Delta_p(w),
 \qquad x'\equiv x^p,\quad c\equiv1\bmod p .
\end{equation}
Both equations hold at the indicated residues by Frobenius. The Jacobian determinant is
\[
 2c\,b'(x')e(x')+b(x)^p c^2 e'(x')
\]
where $b',e'$ denote ordinary derivatives. At $x=0$ it reduces to $(b^2e)'(0)=-1728$. At $x_0$ it reduces to $2b'(x_1)e(x_1)\ne0$ by the unit properties of $r'(x_1)$ and $1+256r(x_1)=3/2$. This proves existence and uniqueness by Hensel lifting. In particular $x'(0)=0$, $x'(x_0)=x_1$, since the second point forces $b(x')=0$ on the prescribed branch. Multiplication of the equations gives $1-1728w(x')=1-1728w'$. Take $s=t(x')$. Since $w(x)=x+O(x^2)$, the expansion of $x'$ begins with $x^p$ with leading coefficient one. Thus $s/t^p$ has constant term one and belongs to $1+p\mathcal O$ by the cancellation argument in Lemma~\ref{lift}. Also $s(x_0)=t_0$. All denominators in Lemma~\ref{isometry} are units at these two points.

\begin{lemma}[Odd row at the branch point]\label{oddrow}
Let $A=A_F(x_0)$ for this lift. Then $\ell=(2/3,1,0)$ satisfies
\[
                            \ell A=\lambda\ell,\qquad \lambda=\pm p .
\]
\end{lemma}
\begin{proof}
First work away from the branch divisor, in the $p$-adic completion of the preceding localization with $b(x)$ also inverted. This ring still embeds into the series at the cusp since $b(0)=1$. In particular $1-1728w$ is invertible here. To compare the two period matrices put
\[
 h=-\tfrac12 D\log B,\quad k=D\log w,\quad
 C(x)=
 \begin{pmatrix}
 1&0&0\\
 h&k&0\\
 Dh+h^2&Dk+2hk&k^2
 \end{pmatrix},\qquad D=\frac{t}{dt/dx}\frac d{dx}.
\]
The coordinate $x'$ as an argument of $C$ always denotes substitution after differentiation. The only extra zero that must be inverted in $k$ near $x_0$ is $b(x)$, since
\[
 k=\frac{t}{dt/dx}\frac{dr/dx}{r}\frac{1-512r}{1+256r}.
\]
The ratio $t/r$ has unit values at zero and at $x_0$. Similarly $k(x')$ is invertible by \eqref{liftpair}. The quantity $B$ and its value at $x'$ are units by \eqref{coord} and the formula for $B$.

At the cusp, $F(t)=B(x)^{-1/2}H(w)$ by the definitions of $B$ and $H$, and the two inverse parameters give the same $q$. Differentiation twice yields
$V(t)=B(x)^{-1/2}C(x)V_1(w)$, and likewise for $x'$. Hence
\begin{equation}\label{matrixchange}
 A_F=\beta C(x)A_1^*(w)C(x')^{-1},\qquad
 \beta=\sqrt{B(x')/B(x)} .
\end{equation}
Here $\beta$ is a unit already before inverting $b$, by lifting $B(x)^{(p-1)/2}$ modulo $p$ with constant term one. The other individual square roots were used only at the cusp. Equation \eqref{matrixchange} follows by cancelling $V_1(w')$ in Lemmas~\ref{isometry} and \ref{levelone}, and then by injectivity of expansion at zero.

Choose the local coordinates $y=b(x)\sqrt{e(x)}$ and $y'=b(x')\sqrt{e(x')}$ at $x_0$ and $x_1$. We may enlarge the unramified ring to take the two square roots of the units, and choose their signs compatibly. Then
\[
 y'=\frac{y^p}{\sqrt{\Delta_p((1-y^2)/1728)}} .
\]
Indeed the squares agree by construction, and the sign can be selected by the first nonzero coefficient. In particular $y'$ is odd in $y$. Both coordinates have unit derivative in their own argument. At either point define $M$ by the same triangular formula as $C$ with $k$ replaced by $Dy$. Thus $M$ is integral and invertible in this local coordinate. The chain rule gives
\[
 C(x)=M(x)E(y),\qquad
 E(y)=\begin{pmatrix}1&0&0\\0&v(y)&0\\0&v'(y)&v(y)^2\end{pmatrix},
 \qquad v(y)=-2y/(1-y^2),
\]
and the same formula in the second coordinate. Set $I_-=\operatorname{diag}(1,-1,1)$. We have $E(-y)=I_-E(y)$ since $v$ is odd and $v'$ even. Consequently
\[
 \beta^{-1} M(x)^{-1} A_F M(x')
             = E(y) A_1^*((1-y^2)/1728) E(y')^{-1} .
\]
The right side changes under $y\mapsto-y$ by conjugation with $I_-$. To justify this even if the orders of poles of $A_1^*$ are unbounded with precision, reduce first modulo $p^a$ for an arbitrary $a\ge1$. Each entry then belongs to the Laurent series ring over the corresponding residue ring, with only finitely many negative powers, since $b(x)$ is a uniformizing coordinate up to a unit. The substitution for $A_1^*$ uses only $w$ and inverses of $1-1728w=y^2$ at this precision. The left side is regular before reduction and does not require the inverse of $b$. Indeed $M(x)$ and $M(x')$ have unit determinants at their respective points, and substitution of the lifted series $x'$ is allowed before localization. The ring of ordinary power series embeds in the Laurent series ring at every precision, even over a ring with nilpotents. Thus its constant coefficient commutes with $I_-$ modulo every $p^a$, and hence exactly.

The second row of this constant matrix has only a middle entry, since two is a unit. Let this entry be $\mu$, let $e_2^{\mathsf t}=(0,1,0)$ and write $M_i$ for $M$ evaluated in the coordinate at $x_i$. The chain-rule matrices were defined before specialization. Lemma~\ref{cm} gives $h(x_i)=-2/3$ and hence
\[
 e_2^{\mathsf t}M_i^{-1}=\ell/(Dy_i)(x_i),\qquad
 e_2^{\mathsf t} M_0^{-1}A=\mu\beta(x_0)e_2^{\mathsf t}M_1^{-1},
\]
where $y_i$ denotes the chosen local coordinate at $x_i$. The two derivative factors are units. Thus $\ell A=\lambda\ell$ with $\lambda=\mu\beta(x_0)(Dy_0)(x_0)/(Dy_1)(x_1)$. The similitude \eqref{rquad} at the point gives $A N(t_0)^{-1} A^{\mathsf t}=p^2N(t_0)^{-1}$ after inversion. As $\ell N(t_0)^{-1}\ell^{\mathsf t}=-1/P(t_0)\ne0$, pairing the eigenvector with itself gives $\lambda^2=p^2$.
\end{proof}

\subsection{Determination of the sign}
Near $t_0$ set $v=(t-t_0)/t_0$. In the notation of \eqref{wr}, modulo $p$ write
$f=f_2v^2+O(v^3)$ and $a=a_1v+O(v^2)$, with $f_2\ne0$ by Section~9. Comparing degree two in \eqref{wr}, using $D=(1+v)d/dv$, gives
\[
 -f_2 a_1=f_2 P(t_0)^{(p-1)/2},\qquad
                  Da(t_0)=a_1=1\bmod p ,
\]
because $P(t_0)=-9$ and $p\equiv3\bmod4$.

At the specialization, expand $\Th_{t_0,t_0}(u+2/3)$ modulo $p^2$. The coefficient of $u$ in this expression is
\[
 p\big(f+(D+2/3)a\big)(t_0)
  +p\,\frac{t_0^{p-1}-1}{p}\big((D+2/3)f\big)(t_0)
 \equiv p\pmod{p^2}.
\]
Indeed the factor $(t_0^{p-1})^u$ gives the last summand, and the input $pu+i+2/3$ gives the $pf$ term. The remaining coefficient comes from varying the upper binomial argument by $pu$. The variation in the lower argument $p(u+X)/2$ sums to zero in each row by reflection, exactly as for \eqref{wr}. By \eqref{rrow} and Lemma~\ref{oddrow} this coefficient is $\lambda$ modulo $p^2$. The sign is therefore positive. Notice that the lift need not specialize with derivative one. The row relation specializes by the values $s=t=t_0$ alone.

\subsection{An independent derivative calculation at prime length}
Here is another way to recover the first moment at the inert primes without using Lemmas~\ref{isometry}--\ref{oddrow}. It supplies a direct check of the local sign. Work with the canonical cusp lift $\widehat x=x(q^p)$, so $t(\widehat x)=s$ as in the proof of \eqref{wr}. This is an identity of series at the cusp. We do not specialize $\widehat x$ at $x_0$.

There is a rational function $R_p(j)$ with $p$-integral coefficients and unit denominator at $j=1728$ such that
\begin{equation}\label{hecke4}
                  E_4(q)/E_4(q^p)\equiv R_p(j)\pmod{p^2}.
\end{equation}
To prove this use the same representatives as in Lemma~\ref{lift}, now at level one, and form
\[
 p^{4p}\prod_{\gamma}
 \left(Z\frac{E_4(\gamma\tau)}
 {(c_\gamma\tau+d_\gamma)^4E_4(\tau)}-1\right).
\]
Write $B_*,-A_*$ for its two leading coefficients. The coset and denominator arguments of Lemma~\ref{lift} give rational functions of $j$ with poles only where $E_4$ vanishes, namely at $j=0$. Indeed the expansions at infinity contain no negative powers of $q$, and multiplication by $p^{4p}$ clears all denominators there. Thus all coefficients are polynomials in $w=1/j$ with $p$-integral coefficients by the integral inverse expansion $q_1(w)$. Reducing the leading product modulo $1-\zeta_p$ gives $B_*\equiv1\bmod p$ as before. Every term of degree below $p$ contains at least one missing factor with argument $(\tau+j)/p$, hence is a multiple of $p^4$. Substituting the actual root $E_4(q)/E_4(q^p)$, a unit at the cusp, proves \eqref{hecke4} with $R_p=A_*/B_*$.

Since $E_4=T^2 B$, we obtain
\[
 R_p(j) B(\widehat x)\equiv B(x)f(t)^2\pmod{p^2}.
\]
Use $\widehat x\equiv x^p\bmod p$ and the previously proved formula $s\equiv t^p(1+p a/f)\bmod p^2$. Taylor expansion at $x^p$ gives the following rational identity, with $B',t'$ denoting derivatives in their argument:
\begin{align*}
 R_p(j)&\equiv\frac{B(x)}{B(x^p)}
 \left[f^2-\frac{B'(x^p)}{B(x^p)t'(x^p)}
       \big((t^p-t(x^p))f^2+p t^p a f\big)\right]\pmod{p^2}.
\end{align*}
Indeed in the expansion of $1/B(\widehat x)$ the first-order term contains $\widehat x-x^p$, which may be replaced by $(s-t(x^p))/t'(x^p)$ at this precision. Multiplying by $f^2$ removes the denominator $f$. Both sides now have unit denominators at the cusp and at $x_0$, so equality of cusp expansions gives the congruence at $x_0$ and of its Taylor coefficients by clearing denominators.

Write $f=f_0+f_1v+f_2v^2+\cdots$ for $v=(t-t_0)/t_0$. By Section~9, $p^2\mid f_0$, $p\mid f_1$, $f_2$ is a unit and $a(t_0)\equiv0\bmod p$. Therefore the right side vanishes through degree two modulo $p^2$. In fact $f^2$ starts in degree at least three at this precision, and $af$ does so modulo $p$. Now $j-1728$ has order two in $v$ with unit leading coefficient by \eqref{coord} and Lemma~\ref{cm}. It follows that $R_p'(1728)\equiv0\bmod p^2$, so the coefficient of $v^3$ also vanishes. Using $Da(t_0)\equiv1\bmod p$ and $x_0^p\equiv x_1\bmod p$ this coefficient, up to the unit $B(x_0)/B(x_0^p)$, is
\[
 f_2\big(2 f_1-p(D\log B)(x_1)\big).
\]
The factor $t^p-t(x^p)$ did not contribute since it is zero modulo $p$ and the cubic coefficient of $f^2$ is divisible by $p$. By Lemma~\ref{cm}, $(D\log B)(x_1)=4/3$. Thus $3Df(t_0)=3f_1\equiv2p\bmod p^2$. In the reflected sum the derivative of $f-pa$ gives $3(Df-pDa)\equiv-p\bmod p^2$. More precisely, the extra factor from differentiating $t^{-p}$ in $\Phi_{p,t}$ multiplies $f-pa\equiv0\bmod p^2$ at $t_0$, and $t_0^{1-p}\equiv1\bmod p$. This recovers $3M(p)-2W_{-2}(p)\equiv-p\bmod p^2$ as in the full transfer.

\section{The corrected dilation and integer assertion}
\begin{proof}[Proof of Theorem~\ref{extra}]\phantomsection\label{pD}
By \eqref{rrow} and the sign just proved,
$\Th_{t_0,t_0}(3u+2)\sim_{t_0}p(3u+2)$ in the inert case. This suffices over the unramified ring since divisibility of a rational integer descends. For the other row \eqref{X} applies with precisely this choice of lift as well. Indeed its proof uses only $s/t^p\in1+p\mathcal O$, the indicated units and the two shifted tests. The square root at $t_0$ reduces to $(-1)^{(p-1)/2}$ and has square one. Thus
\[
 \Th_{t_0,t_0}X\sim_{t_0}p\chi X,\qquad
 \Th_{t_0,t_0}(3u+2)\sim_{t_0}p(3u+2),\qquad
 \chi=\Leg{-1}p .
\]
For split primes the same two relations were already proved in Section~\ref{terminal}. In either case the boundary lemma and the fourth-power block error give, with $M(n)=t_0 L_{t_0}(n)$,
\begin{align*}
 M(pn)&\equiv p\chi M(n)\pmod{p^2n^2},\\
 3M(pn)-2W_{-2}(pn)&\equiv p(3M(n)-2W_{-2}(n))\pmod{p^2n^2}.
\end{align*}
Replace $M(pn)$ in the second congruence by $p\chi M(n)$ from the first. Moving the two terms in $W_{-2}$ to one side gives
\[
 2\big(W_{-2}(pn)-pW_{-2}(n)\big)
   \equiv 3p(\chi-1)M(n)\pmod{p^2n^2}.
\]
The factor two is a unit, giving \eqref{correct}. With $M(1)=1$ and $W_{-2}(1)=2$, the resulting residue is $2p+3p(\chi-1)/2=p(1+3\chi)/2$. At three the direct sum $2-5-216=-219$ is $-3$ modulo nine.

To prove the assertion for every integer $n$, first let $p\ge5$. The first congruence shows by induction that $M(n)$ is divisible by $p^{v_p(n)}$. For the step from $n$ to $pn$ both terms on the right have valuation at least $1+v_p(n)$. The second congruence gives the same conclusion for $3M(n)-2W_{-2}(n)$, hence for $W_{-2}(n)$.

At three take $t=s=t_0$. The formula \eqref{digit} and the block error \eqref{connect} still hold for restricted integral inputs. Here are the needed changes to their proof. We have $g(b)=1+9b(b+1)/2$. In the expansion of $F_0$, the $k=1$ term is divisible by nine and the $k=2$ term by three. For $k\ge3$ the bound $k-v_3(k)-\lfloor\log_3(k+1)\rfloor$ is at least one and tends to infinity. Indeed this is direct through $k=5$, and $k-2\log_3(k+1)>1$ for $k\ge6$. Thus the exponential converges and $C\equiv1\bmod3$. The block identity uses the same factorial splitting and the surplus factor $3^4 N^4$ without analytic division.

Let $\mathcal R_3=\mathbb Z_3\langle u,X\rangle$ and $\mathcal M=\mathbb Z_3+3\mathcal R_3$. Modulo three the image of any integral series under $\Th_{t_0,t_0}$ is constant, since the translated inputs have no variable part modulo three. Moreover the image of $1$ is zero modulo nine. In fact after removing the common unit $(t_0^2)^u C^4$ the sum is
\[
 f(t_0)+3u a(t_0)\pmod9,\qquad
 f(t)=1+2t+18t^2,\quad a(t)=4t+38t^2 .
\]
The lower derivative cancels by reflection and all borrows contain a fourth power of three. The two values are $9/2$ and $15/2$. Thus $\Th_{t_0,t_0}\mathcal M\subset 3\mathcal M$. The input $t_0(3X-(3u+2))/2$ in \eqref{reflection} belongs to $\mathcal M$. For any input in $\mathcal M$, induction on $v_3(n)$ now gives $\Phi_{n,t_0}(G)\in n\mathbb Z_3$. At $n=3N$ divide the transferred input by three and apply the induction hypothesis at $N$, with the surplus error divisible by $(3N)^4$.

Finally, fix $j\ge0$ and expand $(3k+2)\binom kj^4$ in $\binom{k}{d}$, $d\le4j+1$. The coefficients are integers by taking forward differences at zero. The sum of a basis element over $0\le k<n$ is $\binom n{d+1}=n\binom{n-1}{d}/(d+1)$. As $4j+2<2^{j+2}$ for all $j\ge0$ (check $0,1$, then double the bound), one has $v_2(d+1)\le j+1$. The factor $2(-2)^j$ in $2W_{-2}(n)$ absorbs this denominator at two. Summing $0\le j<n$ proves divisibility by the full binary part of $n$, completing the proof.
\end{proof}

\section{Examples and scope}
The value $W_1(5)=27300$ illustrates the zero multiplier at five. At the other parameter $W_{-2}(5)=38460$ is congruent to $10$ modulo $25$. Here the matrix for the ordinary lift is constructed at level two. Requiring a prime away from level ten would omit this example. At $p=7$ the value of $W_{-2}(7)$ is $42$ modulo $49$, whereas $7W_{-2}(1)=14$. Here $M(1)=1$ and the correction $-3p$ in \eqref{correct} changes $2p$ to $-p$. At $p=11$ and $19$ the residues at prime length are $110$ and $342$, respectively. At the same primes and $n=p$, direct evaluation of both sides of \eqref{correct} modulo $p^4$ gives $12221$ and $35017$, respectively. For the first row at $p=5$, the indices $n=124$ and $n=125$ require divisibility by $5^5$ and $5^8$, respectively. The proof uses the terminal argument in the first example and the reflected boundary in the second.

The general variable-argument statement concerns only the weight $2x+y+1$. Neither a general fixed-argument formula for $W_z$ nor a lift of the prime evaluations to arbitrary powers of the prime is claimed. The proof of Theorem~\ref{main} treats the index factors by exact identities and is independent of the finite test ranges below. Priority beyond the cited work has not been established.

\section{Code and reproducibility}
The computational supplement \cite{softwareSeries} contains the code and reference outputs for this paper in directory \texttt{C49}. From the archive root run \texttt{python3 replay.py --paper 49} with assertions enabled. The full archive, including the instructions for independent checks, is available at \href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.

Use Python 3 with assertions enabled and SymPy. Run
\begin{verbatim}
python3 fibre.py
python3 checks.py
python3 inert.py
\end{verbatim}
The first script verifies the rational identity for $J(T)$ and supplies the integer Laurent comparisons for \eqref{coord} and $j$ through degrees $42$ and $40$, respectively. It checks rational identities on the fibre modulo $g$ and verifies the two difference operators and the elimination of $Z$ in Lemma~\ref{jets}. The algebraic degree argument in Section~\ref{ordinary} specifies the finite precision required for the modular identities.

The second script tests the original sums by Pascal's recurrence, with neither digit blocks nor modular parametrization. It checks \eqref{unw} and \eqref{old} at the $45$ and $43$ eligible primes through $199$, and \eqref{minus} and \eqref{one} at $315$ and $611$ pairs. These pairs use all admissible primes through $199$ and $pn\le700$ for $p\le19$ or $pn\le400$ for larger primes. The separate test of Theorem~\ref{moment} uses $1115$ regular triples with $5\le p\le19$, $-4\le t\le6$ and $pN\le260$, together with $140$ multiples of five for the exceptional case. For the regular triples the sign of the root is selected modulo $p$ before Newton iteration. The script also checks $150$ exact boundary evaluations and $1606$ shifted products, of which $516$ involve a borrow. It tests the product identity after cancelling the common shifted factor by its finite-product ratio. The accompanying logs give the software versions and counts.

The third script checks the integer assertion at the first $800$ lengths, and the prime formula at all $138$ odd primes through $800$. It evaluates both laws of \eqref{correct} directly for $pn\le800$, including $501$ inert and $507$ split pairs. The inert tests include $23$ instances with $v_p(n)=1$ and two with $v_p(n)=2$. In addition, it checks $f(t_0)=0$ and $3Df(t_0)=2p$ modulo $p^2$ and $a(t_0)=0$, $Da(t_0)=1$ modulo $p$ for the $39$ inert primes from $7$ through $399$. The derivative formula follows by taking the constant coefficient of $\Th_{t_0,t_0}(3u+2)\sim_{t_0}p(3u+2)$ at $u=X=0$. Finally it verifies $148$ level-one shifted products after cancelling their common complete-unit factors, the rational coordinate identities and the nonzero pairing of the odd row.

\clearpage
\section{Provenance statement}
ChatGPT and OpenAI Codex assisted with the mathematical arguments, exposition and computation. The finite checks are described above. The text combines human writing and AI-generated material. Some parts of this contribution have been checked and understood by a human. No formal verification of the general arguments or independent peer review is claimed.


\begin{thebibliography}{99}
\bibitem{sun} Z.-W. Sun, \emph{Open conjectures on congruences}, Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), 1--99.
\href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}.
\bibitem{pm} S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,
\emph{Supercongruences for Ap\'ery-like sequences and truncated periods},
public preprint, \href{https://hexagonmath.org/pdf/2612.08173v1}{HexagonMath 2612.08173v1} (2026).
\bibitem{early} Z.-W. Sun, \emph{Conjectures and results on $x^2$ mod $p^2$ with $4p=x^2+dy^2$}, in \emph{Number Theory and Related Areas}, Adv. Lect. Math. \textbf{27} (2013), 149--197. See \href{https://arxiv.org/abs/1103.4325v11}{arXiv:1103.4325v11}, p.~18.
\bibitem{beukers} F. Beukers, \emph{Supercongruences using modular forms}, Algebra Number Theory \textbf{20} (2026), 1727--1768.
\href{https://doi.org/10.2140/ant.2026.20.1727}{doi:10.2140/ant.2026.20.1727}.
Numbering as in \href{https://arxiv.org/abs/2403.03301}{arXiv:2403.03301}.
\bibitem{ajr} A. Arnold-Roksandich, K. James and R. Keaton, \emph{Counting eta-quotients of prime level}, Involve \textbf{11} (2018), no.~5, Theorems 2.4 and 2.5.
\href{https://doi.org/10.2140/involve.2018.11.827}{doi:10.2140/involve.2018.11.827}.
\bibitem{softwareSeries}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Computational supplement for six supercongruence papers on Sun's Conjectures 23, 30, 32, 49, 67 and 74},
version 1.0.0, Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25704917}{doi:10.5281/zenodo.25704917}.
\end{thebibliography}
\end{document}